\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx}
\usepackage[section]{placeins}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}{Definition}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\braket}[2]{\langle #1|#2\rangle}

\title{Quantum algorithms for planted travelling salesman instances,\\ in the plane and in logarithmic dimension}
\author{Omar Shehab\\ \small Hudson Valley Theorists, NY\\ \small \href{mailto:shehab@hvts.ai}{\texttt{shehab@hvts.ai}}}
\date{30 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study planted instances of the travelling salesman problem, in which a hidden structure makes the optimal tour shorter than under a null model by a relative gap $\delta$, and ask what a quantum algorithm gains in detecting the structure or estimating the length. The motivation is the cost of quantum error correction: with the overhead of the surface code a quadratic saving is not expected to give an advantage on early fault-tolerant machines, so we look for the regions where the saving is more than quadratic. The answer is a phase diagram drawn twice, for classical and for quantum algorithms, with the dimension on one axis and the gap on the other. In the plane a constant gap is detected in polynomial time by the approximation scheme of Arora, so a quantum algorithm gains at most a polynomial factor. For vanishing gaps we give an explicit planar family, with a unique optimal tour and about $0.43\,n$ hidden bits that enter the length linearly, on which the number of queries to windows of points is of order $n$ classically and about $1/\delta$ in superposition, with matching lower bounds in a range of $\delta$; the saving is quadratic and cannot be larger on this family. In dimension of order $\log N$, where approximation within some constant is NP-hard by a theorem of Trevisan, we carry planted noisy 4XOR through the chain of reductions behind that theorem. Granting the quoted reductions and a degree bound that we read from their figures, planted and null tour lengths differ by a constant relative gap. What we add is a counting argument that tolerates the cycles on which the random amplifiers of Berman et al.\ fail, and $O(\log N)$ appended coordinates from which the 4XOR instance can be read back; reading it back without them is open. Detection on this family is at least as hard as planted 4XOR, and the quantum algorithm of the Kikuchi method, due to Schmidhuber et al., detects it in time about $n^{\ell/4}$ where the best classical algorithms known take about $n^{\ell}$. The family is the 4XOR problem in another form, the saving is relative to known classical algorithms, and low-degree lower bounds from the recent literature support a hard classical phase without fixing the constant in the exponent. We also define a natural planted tour, in which neighbours on a hidden tour are correlated Gaussian points, and prove that in dimension of order $\log N$ it has a constant gap and no hard phase. One section summarises, for contrast, what we have for random points, where the saving for estimating the tour length is again quadratic.
\end{abstract}

\section{Introduction}

A quantum algorithm of the kind studied here would run on logical qubits, and quantum error correction is expensive. In the surface code the number of physical qubits in a logical qubit grows as the square of the code distance $d$, $(2d-1)^2$ for the simplest layout, which comes to between $10^3$ and $10^4$ physical qubits at physical error rates near $10^{-3}$; and a logical operation takes of order $d$ rounds of error detection \cite{Fowler12}. Babbush et al.\ \cite{Babbush21} followed this cost through to running times. With surface-code constructions for superconducting qubits, a logical Toffoli gate costs about ten orders of magnitude more in space and time than a classical gate, and they conclude that a quadratic speedup will not give an advantage on early fault-tolerant machines unless quantum error correction improves substantially, while quartic speedups look far more practical. In their worked example, simulated annealing against a classical computer with $10^6$ parallel cores, the running time at which the quantum computer breaks even is $880$ millennia for a quadratic speedup and $4.9$ hours for a quartic one. Among the few quartic speedups they name is the algorithm of Hastings for tensor principal component analysis \cite{Hastings20}, which the algorithm used in Section~\ref{sec:logdim} generalises. A quadratic saving, then, is the least that a quantum algorithm must exceed to matter in practice. This is the motivation of the paper: we want a phase diagram of a classical optimisation problem that shows where the quantum saving is more than quadratic, and where it is not. For the travelling salesman problem the answer turns out to depend on the dimension. In the plane we find a quadratic saving and no more, and in dimension of order $\log N$ a quartic one, inherited from another problem and conditional in the ways stated below.

An earlier paper \cite{Shehab26} classified the average-case difficulty of the travelling salesman problem for random points, in a diagram with the dimension on one axis: in the plane there is no overlap gap at relative excess $C/\log n$ and the optimum can be found quickly if it is determined locally, which is open; in dimension of order $\log n$ the problem is hard in the worst case \cite{Trevisan00}. All of it concerns classical algorithms. Asking the same questions of quantum algorithms for random points leads mostly to the answer that little changes (Section~\ref{sec:random}). The larger quantum savings that are known for average-case problems are for \emph{planted} problems, in which a hidden structure is to be detected against a null model: the quartic saving for tensor principal component analysis \cite{Hastings20} and for planted noisy $k$XOR \cite{Schmidhuber25}. This paper therefore restricts to planted instances of the travelling salesman problem and draws their phase diagram for classical and for quantum algorithms.

The diagram is Figure~\ref{fig:planted}. Its vertical axis is the planted signal, the relative gap $\delta$ between the optimal tour lengths under the null and the planted model; its horizontal axis is the dimension, with two columns, the plane (or any fixed dimension) and dimension of order $\log N$ for $N$ points. Three quoted theorems fix the classical picture at large (Section~\ref{sec:planted}): a gap above $\frac12$ is detected in polynomial time in any metric, a constant gap in fixed dimension is detected in polynomial time, and in dimension of order $\log N$ some constant gap is NP-hard to detect in the worst case. Within that frame the paper has one result for each column, and a third that qualifies the second.

\begin{figure}[!tbp]
\centering
\includegraphics[width=\textwidth]{tsp_planted_before_after_phase_diagram.png}
\caption{The phase diagram of planted travelling salesman instances before and after this paper: in the plane the quantum saving is quadratic and proved on an explicit family; in dimension of order $\log N$ a quartic saving is inherited from planted 4XOR, conditionally. Panels a and b: the dimension across, the relative gap $\delta$ in optimal tour length between null and planted instances up; panel a for classical algorithms, panel b for quantum algorithms, with a heavy outline on the two regions that differ. The top band is the algorithm of Christofides \cite{Christofides76}, the upper left region the approximation scheme of Arora \cite{Arora98}, the right column the hardness theorem of Trevisan \cite{Trevisan00}. Panel c: the number of window queries on the planar family $\mathcal Z_n$ of Theorem~\ref{thm:snake} as a function of the gap; the classical lower bound is proved for $\delta\le0.015/\sqrt n$, the classical upper bound is Remark~\ref{rem:sampling}, and the quantum bounds are tight up to logarithms and a factor $r^2$ in the window radius. Panel d: the time to detect the planted structure in the family of Section~\ref{sec:logdim}, which encodes planted noisy 4XOR with $n$ variables and $m$ constraints in $N$ points; $\ell$ is the level of the Kikuchi method, the classical time is that of the best algorithms known \cite{SH26,Mao26}, the quantum time is quoted from \cite{Schmidhuber25,SH26}, the constant gap is Proposition~\ref{prop:chain}, which rests on quoted reductions, and the transfer of the quantum algorithm needs the instance to be read back from the points (Lemma~\ref{lem:order}). The planted correlated tour of Section~\ref{sec:natural}, in the same column, is solved in polynomial time. All panels are schematic. Planted families in the plane other than $\mathcal Z_n$ are not classified.}
\label{fig:planted}
\end{figure}

\paragraph{The plane.} A constant gap leaves nothing for a quantum algorithm beyond a polynomial factor, because the classical problem is already in polynomial time. For gaps that tend to zero we give an explicit family $\mathcal Z_n$ of sets of $n$ points with about $0.43\,n$ hidden bits, each of which moves one point and lengthens the unique optimal tour by the same amount. With queries that return the points in a window around a given point, estimating the length to a fixed small absolute error takes order $n$ queries classically and about $\sqrt n$ in superposition, and for larger errors about $1/\delta$ in superposition against at most order $1/\delta^2$ classically (Theorem~\ref{thm:snake}, Remark~\ref{rem:sampling}). The saving is quadratic, and on this family it cannot be larger; by the standard of \cite{Babbush21} it is not a route to an advantage, the more so as it is counted in queries and not in time. We explain in Section~\ref{sec:plane} why we do not expect more from other planted structures in the plane, without a theorem to that effect.

\paragraph{Logarithmic dimension.} The hardness of approximation in dimension $\log N$ is proved by a chain of reductions that starts from systems of linear equations modulo 2. Planted noisy $k$XOR is such a system, and it is the problem for which a quartic quantum saving is known \cite{Schmidhuber25,SH26}. Section~\ref{sec:logdim} pushes planted noisy 4XOR through the chain. The result is a planted family of $N=\Theta(m)$ points in $\{0,1\}^{O(\log N)}$ whose detection problem is at least as hard as planted 4XOR, since the map is computable in polynomial time. In the other direction, granting the quoted reductions, the planted instances have tours shorter by a constant relative gap (Proposition~\ref{prop:chain}); the random amplifiers of the second reduction need not all succeed, because the cycles on which they fail carry few of the equations (Lemma~\ref{lem:amplify}). The quantum algorithm for planted 4XOR applies once the instance is read back from the points, which Lemma~\ref{lem:order} arranges by appending $O(\log N)$ coordinates that carry the instance, at a negligible relative change in every distance; reading it back without them is open. We state plainly what this is: the 4XOR problem written as a travelling salesman instance, with a saving relative to the classical algorithms known today.

\paragraph{A natural planted tour.} Section~\ref{sec:natural} asks what happens for a planted tour that is not an encoding. In the planted correlated tour, the points are Gaussian vectors and neighbours on a hidden tour are correlated. In dimension of order $\log N$ the hidden tour is the optimal tour and is shorter than every tour of a null sample by a constant factor (Proposition~\ref{prop:nn}); it is detected by a polynomial of degree two whenever $\rho^2d\to\infty$ (Proposition~\ref{prop:deg2}) and recovered by nearest neighbours. So the hard phase of the right column is a property of the encoded family and not of planted tours in high dimension as such.

\paragraph{What is proved, quoted and assumed.} Theorem~\ref{thm:snake}(a), the construction of $\mathcal Z_n$ and Lemmas~\ref{lem:xorgap}, \ref{lem:split}, \ref{lem:consistent}, \ref{lem:amplify} and~\ref{lem:order} and Propositions~\ref{prop:deg2} and~\ref{prop:nn} are proved here. Theorem~\ref{thm:snake}(b) and (c) apply the adversary theorem of Ambainis \cite{Ambainis02} and a mean estimator of Hamoudi \cite{Hamoudi21}. In Section~\ref{sec:logdim} the reductions are quoted from \cite{BK99,BK01,EK06,Trevisan00} and the quantum algorithm from \cite{Schmidhuber25,SH26}; Proposition~\ref{prop:chain} is proved from those quoted statements and from a bound on the degree of a graph that we read from the figures of \cite{EK06}, and Section~\ref{sec:open} lists what was not verified. The results for random points in Section~\ref{sec:random} are proved, quoted or simulated as stated in Appendix~\ref{app:random}.

\section{Planted instances and the frame of the diagram}\label{sec:planted}

Fix a norm on each space $\mathbb R^d$, and for a finite set $X\subset\mathbb R^d$ write $|X|$ for its number of points and $L(X)$ for the length of a shortest closed tour through all of them.

\begin{definition}[planted travelling salesman problem]\label{def:planted}
A \emph{planted travelling salesman problem} consists, for each value of a size parameter $n$, of the following.
\begin{enumerate}
\item[(a)] A dimension $d=d(n)$, a set $\Theta_n$ of \emph{hidden structures}, and a probability distribution $\pi_n$ on $\Theta_n$.
\item[(b)] For each $\theta\in\Theta_n$ a probability distribution $\mathbb P_{n,\theta}$ on finite subsets of $\mathbb R^{d}$. The \emph{planted distribution} $\mathbb P_n$ is that of a set $X$ drawn from $\mathbb P_{n,\theta}$ with $\theta$ drawn from $\pi_n$.
\item[(c)] A \emph{null distribution} $\mathbb Q_n$ on finite subsets of $\mathbb R^{d}$.
\item[(d)] A \emph{gap} $\delta=\delta(n)>0$ and a threshold $\Lambda_n(N)>0$ for each number of points $N$, such that, as $n\to\infty$,
\[
\mathbb P_n\bigl[L(X)\le\Lambda_n(|X|)\bigr]\to1
\qquad\text{and}\qquad
\mathbb Q_n\bigl[L(X)\ge(1+\delta)\Lambda_n(|X|)\bigr]\to1 .
\]
\end{enumerate}
An algorithm solves \emph{detection} if, given $X$, it answers ``planted'' or ``null'' and for all large $n$ errs with probability at most $\frac13$ under each of $\mathbb P_n$ and $\mathbb Q_n$. It solves \emph{recovery} if, given $X$ drawn from $\mathbb P_{n,\theta}$, it returns $\theta$, or a tour of length at most $\Lambda_n(|X|)$, with probability at least $\frac23$. It solves \emph{estimation} if, for every $X$ in the support of either distribution, it returns a number within the factor $1\pm\delta/3$ of $L(X)$ with probability at least $\frac23$. The cost of an algorithm is its running time, or its number of queries when the way it reaches the points is restricted; the access model is then part of the problem.
\end{definition}

Three remarks on the definition. The hidden structure shortens the optimal tour, and (d) is what makes this precise: the two distributions are separated by the tour length alone, so that every method of computing or bounding $L$ is a detection algorithm. For $\delta<1$ estimation implies detection, since $(1-\frac\delta3)(1+\delta)>1+\frac\delta3$; recovery of a short tour implies it trivially. The number of points may be random and may differ between the two distributions, which is why the threshold is a function of $|X|$, a quantity the algorithm sees. The three planted problems of this paper are instances. In Section~\ref{sec:plane} the hidden structure is a string of bits, both distributions are of the planted kind with different priors on the bits, and we state the stronger task of estimation, with $\delta$ the accuracy relative to $L$. In Section~\ref{sec:logdim} it is the hidden assignment of a system of equations, and in Section~\ref{sec:natural} a hidden tour.

\paragraph{Five places where such instances arise.}
The definition is meant to capture a common situation: a tour is wanted through points that were produced by a design or by a generating process, so that a short tour exists for a reason, and the question is what it costs to notice or to use that reason. We list five. In each the travelling salesman formulation, or the use of instances with planted solutions, is documented in the cited source; reading the setting as a planted problem in the sense of Definition~\ref{def:planted} is ours, and we claim none of our results for these settings.
\begin{enumerate}
\item[1.] \emph{Component placement on circuit boards.} The points are component positions on the board and the tour is the placement sequence of the machine. The survey \cite{Ayob02} records travelling salesman formulations for several types of machine, with the Chebyshev distance where the two axes move independently, and generalised variants where the movements of feeder and turret enter the cost. The hidden structure, in our reading, is the designer's layout; the null is a board with the same number of positions and no layout. This is the planar column of Figure~\ref{fig:planted} up to the choice of norm, and the family of Section~\ref{sec:plane}, a lattice with small displacements, is a caricature of it.
\item[2.] \emph{Sequencing the tasks of a robot arm.} The points are the targets of a spot-welding, spray-painting or drilling job. Each target can be reached in several joint configurations, so the full problem is a generalised travelling salesman problem; \cite{SuarezRuiz18} order the targets by an ordinary travelling salesman tour in the workspace and choose the joint configurations afterwards, for 245 drilling targets on a panel. The hidden structure, in our reading, is the pattern in which the targets are laid out on the workpiece. The dimension is fixed and small, so this too falls in the left column.
\item[3.] \emph{Ordering the rows of a table for compression.} The points are rows, compared by the number of columns in which they differ. Minimising the number of runs is a shortest Hamiltonian path, which one added row turns into a travelling salesman problem, and the best orderings come from travelling salesman heuristics \cite{Lemire12}. The hidden structure is dependence between columns and skewed frequencies of values: in that paper the gains are larger on skewed tables than on uniform ones, and shuffling the columns of one real table independently turned a threefold gain into a loss. The dimension is the number of columns, $4$ to $42$ for its tables of $2\times10^5$ to $2.4\times10^8$ rows, which is of the order of the logarithm of the number of rows; this is the right column of the figure, over large alphabets and not over bits.
\item[4.] \emph{Placing probes on a DNA array, and assembling a sequence.} The points are probe sequences, typically of length 25, and a placement should minimise the total border length: the number of positions in which probes at adjacent sites differ, summed over the synthesis masks. \cite{Kahng03} report that the earlier method of Hannenhalli et al.\ orders the probes by a travelling salesman heuristic under Hamming distance and then threads the tour onto the array; Hamming distance is the exact cost only when all probes are synthesised in step. The dimension is the probe length. The structure reported there is pairs of probes that differ in the middle position only, and the same source states that probe sets have no natural locality, so the planted reading is weak here. It is stronger in shotgun sequence assembly, where the fragments are substrings sampled from a hidden sequence and a short layout exists because of that sequence; there the layout is formulated as a maximum-weight branching in a graph of overlaps, a relative of the shortest common superstring problem and not a travelling salesman problem in a metric space \cite{Kececioglu95}.
\item[5.] \emph{Benchmarks with a known answer.} Instances with a planted solution are an established way to test optimisation heuristics and quantum hardware, because the optimum is known without solving the instance: planted ground states for quantum annealers \cite{Hen15}, and planted systems of XOR equations without noise \cite{Kowalsky22}, a relative of planted noisy $k$XOR, which over the field of two elements and with constant $k$ is the decision form of sparse learning parity with noise, a problem on which cryptographic assumptions rest \cite{Schmidhuber25,Dao23}. The family of Section~\ref{sec:logdim} is a benchmark of this kind for the travelling salesman problem: a tour of length at most $\Lambda$ is known to whoever generated the instance and, as far as is known, is hard to find for everyone else.
\end{enumerate}

Three theorems from the literature fix the classical diagram wherever they apply, for any planted problem, since each computes or bounds $L$ for every instance. We quote them.
\begin{enumerate}
\item[(i)] In any metric space a tour of length at most $\frac32L$ is found in polynomial time \cite{Christofides76}. A gap $\delta>\frac12$ is therefore detected in polynomial time in every dimension.
\item[(ii)] In the plane a tour of length at most $(1+\varepsilon)L$ is found in time $n(\log n)^{O(1/\varepsilon)}$ by a randomised algorithm, and in fixed dimension $d$ in time $n(\log n)^{(O(\sqrt d/\varepsilon))^{d-1}}$ \cite{Arora98}. A constant gap in fixed dimension is therefore detected in polynomial time. For $\delta\to0$ the bound $n(\log n)^{O(1/\delta)}$ is polynomial only while $1/\delta=O(\log n/\log\log n)$.
\item[(iii)] In dimension at least $c\log n$, for every $\ell_p$ norm, there is a constant $\varepsilon_0>0$ such that finding a tour of length at most $(1+\varepsilon_0)L$ is NP-hard \cite{Trevisan00}.
\end{enumerate}
Two consequences shape the rest of the paper. A quantum saving that is more than polynomial at a constant gap can only occur in growing dimension. And in the plane the only room is at vanishing gaps, where the general algorithm of (ii) is slow and what can be done depends on the planted structure and on how the algorithm reaches the points. Figure~\ref{fig:planted} is drawn on this frame: panels a and b carry (i) to (iii) and the families studied here, and panels c and d give the costs on each family.

\section{The plane: a family with a quadratic saving}\label{sec:plane}

Let $X=(X_1,\dots,X_n)$ be points in the unit square. A \emph{window query} at index $i$ with radius $r$ returns the points of $X$ within distance $r/\sqrt n$ of $X_i$, that is within $r$ mean spacings. A query in superposition is the corresponding unitary on an index register and an answer register. The family below is built so that the optimal tour is known in form, each hidden bit changes its length by the same amount, and a window sees only a bounded number of hidden bits.

\begin{theorem}[a family on which the separation is proved]\label{thm:snake}
Let $R\ge26$ be even and $n=3R^2$. There is a family $\mathcal Z_n$ of $2^{n'}$ sets of $n$ points in the unit square, described in the proof, with $n'\ge0.43\,n$ \emph{movable} points, each in one of two positions, and the other points fixed, such that for every set of the family: the two neighbours of each point in the optimal tour are its two nearest points, at distance less than $0.62/\sqrt n$; and $L=L_0+c\,K$, where $K$ is the number of movable points in their second position and $0.0355/\sqrt n\le c\le0.037/\sqrt n$. For window queries of radius $r\ge1$ and absolute error $\varepsilon$:
\begin{enumerate}
\item[(a)] any classical procedure that makes $t$ window queries, adaptively and with randomness, and outputs $L$ within $\varepsilon\le\frac1{100}$ with probability at least $2/3$ on every set of $\mathcal Z_n$ has $t\ge n/(81000\,r^2)$;
\item[(b)] if $1/\sqrt n\le\varepsilon\le\sqrt n/300$, a quantum procedure with the same guarantee makes $\Omega\bigl(\sqrt n/(\varepsilon\,r^2)\bigr)$ window queries in superposition (by Theorem~2 of \cite{Ambainis02});
\item[(c)] there is a quantum procedure that outputs $L$ within $\varepsilon\le1$ with probability at least $1-\kappa$ on every set of $\mathcal Z_n$ using $\tilde O\bigl(\sqrt n\,\varepsilon^{-1}\log(1/\kappa)\bigr)$ window queries of radius $1$ in superposition, by Theorem~4.2 of \cite{Hamoudi21}.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:proofs}. The points of a set of $\mathcal Z_n$ lie along a closed curve that fills the square, on a lattice of step $a=1/(3R-2)$, and a movable point in its second position is displaced by $a/4$ across the curve. As a planted problem: the null model puts $K_0$ movable points in their second position and the planted model $K_0-\Delta$, the tour lengths differ by $c\Delta$, and since $0.577\sqrt n\le L\le0.63\sqrt n$ for every set of the family an absolute error $\varepsilon$ corresponds to a relative gap $\delta=\varepsilon/L$ between $1.58\,\varepsilon/\sqrt n$ and $1.74\,\varepsilon/\sqrt n$.

\begin{remark}[a classical upper bound by sampling]\label{rem:sampling}
Let $g(i)$ be half the sum of the distances from $X_i$ to its two nearest points, which one window query of radius $1$ returns, so that $L=\sum_ig(i)$ on $\mathcal Z_n$ and $a\le g(i)\le1.04\,a$ (proof of Theorem~\ref{thm:snake}(c)). For $t$ independent uniform indices the estimate $\frac nt\sum_jg(i_j)$ has mean $L$ and standard deviation at most $0.012\sqrt{n/t}$, so by Chebyshev's inequality $t=\lceil n/(2300\,\varepsilon^2)\rceil$ queries give $L$ within $\varepsilon$ with probability at least $\frac23$. In terms of the relative gap this is at most $1/(760\,\delta^2)+1$ queries, and never more than the $n$ queries that read every point.
\end{remark}

Together, for a fixed window radius: at absolute error $\varepsilon\le\frac1{100}$, that is $\delta\le0.015/\sqrt n$, the number of window queries is of order $n$ classically, by part (a), and $\tilde\Theta(\sqrt n/\varepsilon)$ in superposition for $\varepsilon\ge1/\sqrt n$, by parts (b) and (c); for $\frac1{100}\le\varepsilon\le\sqrt n/300$, that is up to $\delta\le1/190$, it is $O(n/\varepsilon^2)$ classically by Remark~\ref{rem:sampling} and $\tilde\Theta(\sqrt n/\varepsilon)$ in superposition. In units of the gap these are $1/\delta^2$ and $1/\delta$, as in panel c of Figure~\ref{fig:planted}. We have not proved a classical lower bound of order $1/\delta^2$ for $\varepsilon>\frac1{100}$; it would follow from the argument of part (a) with a smaller bias, and we have not written it. The upper bound of (c) and the lower bound of (b) differ by the factor $r^2$, and the counts are of queries, not of time.

\paragraph{Why the saving on $\mathcal Z_n$ is quadratic and no more.} The length is $L_0+cK$, a linear function of the hidden bits. Estimating it is estimating the mean of a bit string, for which the quadratic saving of quantum counting is optimal \cite{Ambainis02,Hamoudi21}; part (b) is that lower bound carried to window queries. In the language of \cite{Schmidhuber25}, the planted signal has degree one in the hidden variables. The quartic savings of \cite{Hastings20,Schmidhuber25} are for signals of degree three or more, where the classical algorithm works with a matrix indexed by sets of $\ell$ variables and the quantum algorithm gains a square root from amplitude amplification and a second one from a guiding state built from the input.

\paragraph{Other planted structures in the plane.} We have no theorem that bounds the quantum saving for every planted family in the plane, and Figure~\ref{fig:planted} marks them as not classified. Three observations limit what can be expected. First, by (ii) of Section~\ref{sec:planted}, at a constant gap there is nothing to gain beyond a polynomial. Second, the natural planted model in which a hidden tour is given small independent weights and all other pairs larger ones has no hard regime: a linear programme recovers the hidden tour down to the information-theoretic threshold \cite{Bagaria20}. It is not a planar model, since the weights are independent, and in the terms above the length of a tour is a quadratic form in the indicator of the hidden cycle, which \cite{Schmidhuber25} single out as the case their method does not improve. Third, a structure planted in a region of the plane interacts with the rest of the instance only through the points near its boundary, by the locality that makes the scheme of (ii) work, and we do not see how to make the length depend on hidden variables through terms of degree three or more that are spread over the instance, which is what the Kikuchi method needs. This third point is a heuristic, not a proof.

\section{Logarithmic dimension: a family that encodes planted 4XOR}\label{sec:logdim}

\subsection{Planted noisy 4XOR and the gap in violated constraints}

Let $z\in\{\pm1\}^n$ be hidden and uniformly random. An instance $I$ consists of $m$ constraints $(S_j,b_j)$, where $S_j$ is a uniformly random set of four indices and $b_j\in\{\pm1\}$; an assignment $x\in\{\pm1\}^n$ \emph{violates} constraint $j$ if $\prod_{i\in S_j}x_i\ne b_j$. Under the null distribution the $b_j$ are independent and uniform. Under the planted distribution with advantage $\rho\in(0,1]$, $b_j=\prod_{i\in S_j}z_i$ with probability $\frac12(1+\rho)$ and the opposite sign otherwise, independently. Write $v(I)$ for the least number of constraints violated by any assignment. This is the Planted Noisy $k$XOR problem of \cite{Schmidhuber25} with $k=4$.

\begin{lemma}[the gap in the number of violated constraints]\label{lem:xorgap}
If $m\ge64\,n/\rho^2$, then with probability tending to one as $n\to\infty$, $v(I)\le\frac12(1-\rho)m+\frac18\rho m$ under the planted distribution and $v(I)\ge\frac12m-\frac18\rho m$ under the null. The two values differ by at least $\frac14\rho m$.
\end{lemma}

\begin{proof}
Under the planted distribution the number of constraints violated by $z$ is binomial with mean $\frac12(1-\rho)m$, and by Hoeffding's inequality it exceeds the mean by $\frac18\rho m$ with probability at most $\exp(-\rho^2m/32)\le e^{-2n}$. Under the null, for a fixed assignment the number of violated constraints is binomial with mean $\frac12m$, and it is below $\frac12m-\sqrt{mn}$ with probability at most $e^{-2n}$; summing over the $2^n$ assignments gives probability at most $(2/e^2)^n$, and $\sqrt{mn}\le\frac18\rho m$ because $m\ge64\,n/\rho^2$.
\end{proof}

\subsection{The chain of reductions}

The hardness theorem (iii) of Section~\ref{sec:planted} is proved by composing reductions from systems of equations modulo 2 with three variables in each equation \cite{Hastad01}, to such systems in which every variable occurs three times, to the travelling salesman problem with distances one and two, to points in a Hamming cube. We follow the same chain, with a first step that brings four variables down to three.

\emph{Step 1: from four variables to three.} Replace each constraint $x_{i_1}x_{i_2}x_{i_3}x_{i_4}=b$ by the two constraints $x_{i_1}x_{i_2}y=b$ and $y\,x_{i_3}x_{i_4}=1$, with a new variable $y$ for each constraint. This gives a system $I'$ with $n+m$ variables and $2m$ constraints of three variables.

\begin{lemma}\label{lem:split}
$v(I')=v(I)$.
\end{lemma}

\begin{proof}
Fix the values of the original variables. If they satisfy a constraint of $I$, the choice $y=b\,x_{i_1}x_{i_2}$ satisfies both of its replacements. If they violate it, every choice of $y$ violates exactly one of the two, since the product of the two replacements is the original constraint. So the least number of violated constraints of $I'$ over the new variables, for fixed original variables, is the number of constraints of $I$ that they violate.
\end{proof}

\emph{Step 2: every variable three times} (Berman et al.\ \cite{BK99,BK01}, in the form described in \cite{EK06}; they write each equation a number of times that grows with the instance, we a constant number $r$ of times, and the counting argument that makes a constant $r$ suffice, Lemmas~\ref{lem:consistent} and~\ref{lem:amplify}, is ours). Fix an even integer $r\ge2$ and write every equation of $I'$ $r$ times. The system $I'_r$ so obtained has $2mr$ equations and $v(I'_r)=r\,v(I)$, since an assignment violates all copies of an equation or none. Now a variable that occurs $t$ times is replaced by $7t$ variables arranged on a cycle, joined by equations $x_i\oplus x_{i+1}=0$ along the cycle; every seventh is a \emph{contact}, which takes the place of one occurrence of the original variable, and the others are \emph{checkers}, joined in pairs by equations $x_i\oplus x_j=0$ along a perfect matching of the checkers, which we draw uniformly at random and independently for each cycle. The result is a system $H$ in which every variable occurs exactly three times, with $m_3=2mr$ equations of three variables, $m_2=60\,mr$ equations of two variables, $6mr$ contacts and at most $n+m$ cycles, one for each variable of $I'$ that occurs in an equation. Call a cycle with its matching an \emph{amplifier} if every set $U$ of its vertices is separated from the rest by at least as many edges as the smaller of the numbers of contacts inside and outside $U$. Let $p(t)$ be the probability that a cycle with $t$ contacts and a uniformly random matching is not an amplifier. We quote one fact: a cycle with $2\nu$ contacts and a uniformly random matching is an amplifier with probability $1-O(\nu^{-3})$ (Berman et al.\ \cite{BK01}, Theorem~1). Hence $p(t)\to0$ as $t\to\infty$ over even $t$, and this convergence is all we use. The matching is unrestricted, as in \cite{BK01}; the systems of \cite{BK99} match two classes of checkers with each other, and the theorem of \cite{EK06} used in Step~3 asks nothing of the matching.

\begin{lemma}[consistency, with and without amplifiers]\label{lem:consistent}
Take an assignment to $H$ and one cycle, and give all variables of the cycle the value that the majority of its contacts have. If the cycle is an amplifier, the number of violated equations does not increase. For any cycle with $t$ contacts it increases by at most $t/2$.
\end{lemma}

\begin{proof}
Let $U$ be the set of vertices of the cycle whose value changes. It holds at most half of the contacts. After the change every equation of two variables in the cycle is satisfied, so the number of violated ones drops by the number of edges between $U$ and the rest, and the only equations that can become violated are those of three variables at the contacts in $U$, at most $t/2$ of them. If the cycle is an amplifier the number of edges leaving $U$ is at least the number of contacts in $U$.
\end{proof}

\begin{lemma}[most contacts lie on amplifiers]\label{lem:amplify}
Let $\eta>0$, and let $r$ be even and so large that $p(t)\le\eta$ for all even $t\ge r$. If $m\ge n$, then with probability tending to one as $n\to\infty$,
\[
r\,v(I)-6\eta\,mr\ \le\ v(H)\ \le\ r\,v(I).
\]
\end{lemma}

\begin{proof}
An assignment to $I'_r$ extends to one of $H$ that is constant on every cycle and violates the same number of equations, so $v(H)\le v(I'_r)=r\,v(I)$. For the other inequality let $Z$ be the number of contacts on cycles that are not amplifiers. Applying Lemma~\ref{lem:consistent} to every cycle turns an assignment to $H$ into one that is constant on cycles, that is an assignment to $I'_r$, at a cost of at most $Z/2$ further violated equations; so $v(I'_r)\le v(H)+Z/2$, and it suffices to show $Z\le12\,\eta\,mr$. A cycle has $t=2r$ contacts if it comes from a variable introduced in Step 1 and $t=r\,\deg(x)$ if it comes from an original variable $x$ in $\deg(x)$ constraints; in both cases $t$ is even and at least $r$, a variable in no constraint having no cycle. Given $I$, the cycles are independent, so $\E[Z\mid I]\le\eta\cdot6mr$ and $\Var(Z\mid I)\le\eta\,t_{\max}\cdot6mr$, where $t_{\max}$ is the largest number of contacts on a cycle. By Chebyshev's inequality $\Pr(Z\ge12\,\eta\,mr\mid I)\le t_{\max}/(6\eta\,mr)$. Finally $\deg(x)$ is binomial with mean $\mu=4m/n$, and a binomial variable exceeds $a\ge6\mu$ with probability at most $2^{-a}$, a standard form of the Chernoff bound; with $a=6\mu+2\log_2n$ and a union over the $n$ variables, $t_{\max}\le r(24m/n+2\log_2n+2)$ with probability at least $1-1/n$, and then $t_{\max}/(6\eta\,mr)\to0$ because $m\ge n$.
\end{proof}

\emph{Step 3: distances one and two} (Engebretsen et al.\ \cite{EK06}, Theorem~3.1; quoted). Write the equations along the cycles as $x_i\oplus\bar x_{i+1}=1$. Then every variable of $H$ occurs three times, twice unnegated and once negated, and $H$ has $n_H=42\,mr$ variables, $42\,mr$ equations of the form $x\oplus\bar y=1$, $18\,mr$ of the form $x\oplus y=0$, and $m_{3,0}$ and $m_{3,1}$ equations of three variables with right-hand sides $0$ and $1$, where $m_{3,0}+m_{3,1}=2mr$ and $m_{3,1}$ is $r$ times the number of constraints of $I$ with $b_j=-1$. For an arbitrary system of this form, \cite{EK06} construct in polynomial time a graph $G_H$ with
\[
N=16\,n_H+42\,mr+18\,mr+3m_{3,0}+5m_{3,1}=738\,mr+2m_{3,1}
\]
vertices, and with it the metric on the vertices that is $1$ on edges and $2$ elsewhere, such that: an assignment that violates $u$ equations of $H$ gives a tour of length $N+u$; and from a tour of length $N+u$ one constructs an assignment that violates at most $u$ equations. Hence the optimal tour of $G_H$ has length $T=N+v(H)$, and $738\,mr\le N\le740\,mr$. The theorem is stated for every system of the form above, and its proof works by transforming a tour inside the gadgets; it uses no expansion property of the system, so cycles that are not amplifiers do no harm here. A later reduction from the systems of \cite{BK99} to distances one and two gives tours of length $8m_2+27m_3+3c+1+u$, with $c$ the number of cycles, about $534\,mr$ in place of $740\,mr$ (\cite{KS12}, Theorem~6(i)); its proof is given there in outline and for those systems only, and we do not use it.

\emph{The degree of $G_H$.} The graph consists of a gadget of sixteen vertices for each variable of $H$ and, for the equations, further vertices of which each equation gadget shares one with the next (\cite{EK06}, Figures~15 to~19). Counting neighbours in those figures we find at most four at a vertex of a variable gadget and at most six at a vertex shared by two equation gadgets. We write $B$ for the maximum degree and use only that $2\le B$ and that $B$ is bounded by an absolute constant, six by our count; this rests on our reading of the figures, since \cite{EK06} gives no list of edges.

\emph{Step 4: into the Hamming cube} (Trevisan \cite{Trevisan00}, Lemmas~6 and 9; quoted). For every $\gamma>0$ there are $k=O(\log(BN)/\gamma^2)$ and $D$, and a map from the $N$ vertices of $G_H$ to $\{0,1\}^k$ computable in deterministic polynomial time, such that the Hamming distance between the images of two vertices is within a factor $1\pm\gamma$ of $D_1=DB/(B+1)$ if they are adjacent and of $D$ if they are not. The $\ell_1$ distance on $\{0,1\}^k$ is the Hamming distance, and the $\ell_p$ distance is its $p$-th root. The construction needs the number of points to be a power of two, which \cite{Trevisan00} obtains by adding dummy points. We add isolated dummy vertices to $G_H$, at distance two from every vertex, embed, and keep only the images of the original vertices: the conditions above concern pairs of points, so they hold for the points kept, and $k$ changes by a constant factor. The proof of Lemma~9 in \cite{Trevisan00} leaves its last verification to the reader, and it goes as follows: the sampling changes each distance by at most $\gamma k/3$, and every distance before sampling is at least the fraction $B/(2(B+1))$ of the dimension, so the relative error is at most $2(B+1)\gamma/(3B)\le\gamma$ when $B\ge2$.

We call $\Phi(I)$ the set of $N$ points of $\{0,1\}^k$ obtained from $I$ by the four steps. The map $\Phi$ is computable in randomised polynomial time.

\begin{proposition}[a constant gap, from the quoted reductions]\label{prop:chain}
Grant the three quoted statements, namely Theorem~1 of \cite{BK01}, Theorem~3.1 of \cite{EK06} and Lemmas~6 and~9 of \cite{Trevisan00}, and that the degree of $G_H$ is at most a constant $B$. Let $\rho\in(0,1]$, let $r$ be as in Lemma~\ref{lem:amplify} for $\eta=\rho/48$, let $m\ge64\,n/\rho^2$, and take $\gamma=\rho/(96000(B+1))$ in Step 4. Then $\Phi(I)$ consists of $N$ points of $\{0,1\}^k$, where $738\,mr\le N\le740\,mr$ and $k=O(B^2\rho^{-2}\log N)$, and there is a number $\Lambda$, determined by $n$, $m$, $\rho$, $r$, $N$ and the construction, such that with probability tending to one the optimal tour of $\Phi(I)$ in the $\ell_1$ norm has length at most $\Lambda$ if $I$ is planted and at least $(1+\delta)\Lambda$ if $I$ is null, with $\delta=\rho/(12000(B+1))$.
\end{proposition}

\begin{proof}
Let $\bar v=\frac12(1-\rho)m+\frac18\rho m$. By Lemmas~\ref{lem:split}, \ref{lem:amplify} and~\ref{lem:xorgap} and Step 3, with probability tending to one the optimal tour of $G_H$ has length $T\le N+r\bar v$ for planted instances and
\[
T\ \ge\ N+r\bigl(\tfrac12m-\tfrac18\rho m\bigr)-6\eta\,mr\ =\ N+r\bar v+\tfrac18\rho\,mr
\]
for null ones. A tour of $G_H$ of length $T'$ uses $T'-N$ pairs at distance two and $2N-T'$ edges, so its length in the Hamming cube is within a factor $1\pm\gamma$ of
\[
D_1(2N-T')+D(T'-N)=\frac{D}{B+1}\bigl(BN+(T'-N)\bigr),
\]
which is increasing in $T'$. Hence the optimal tour of $\Phi(I)$ has length at most $\Lambda=(1+\gamma)\frac D{B+1}(BN+r\bar v)$ for planted instances and at least $\frac{1-\gamma}{1+\gamma}\bigl(1+g\bigr)\Lambda$ for null ones, where
\[
g=\frac{\rho\,mr/8}{BN+r\bar v}\ge\frac{\rho\,mr/8}{(B+1)N}\ge\frac{\rho}{5920\,(B+1)},
\]
using $r\bar v\le mr\le N\le740\,mr$. Our $\gamma$ is at most $g/16$, and already for $\gamma\le g/8$ we have $\frac{1-\gamma}{1+\gamma}(1+g)\ge(1-\frac g4)(1+g)\ge1+\frac g2$; the factor of two to spare is used in Lemma~\ref{lem:order}.
\end{proof}

The proposition does not need the planted instances to be satisfiable: the embedding of Step 4 preserves both distances up to the factor $1\pm\gamma$, so tour lengths transform by an increasing affine map up to that factor, and any constant relative gap in the metric of Step 3 survives when $\gamma$ is small against it. Nor does it need every cycle to be an amplifier: Lemma~\ref{lem:amplify} charges the cycles that fail to the gap. In the $\ell_2$ norm the two distances are $\sqrt{D_1}$ and $\sqrt D$ up to factors $1\pm\gamma$ and the same argument applies with other constants. Without the sampling step of \cite{Trevisan00} the embedding is exact, $\gamma=0$, in dimension $(B+1)N$. The value of $r$ is a constant that depends on $\rho$ through the unspecified constant in the bound $O(\nu^{-3})$, so $N$ is of order $m$ with a constant we cannot name.

\subsection{What a quantum algorithm gains}

One direction is immediate. Since $\Phi$ is computable in randomised polynomial time, an algorithm that tells $\Phi(I)$ for planted $I$ from $\Phi(I)$ for null $I$ gives one for planted noisy 4XOR with a polynomial overhead. Detection on the family is at least as hard as planted noisy 4XOR.

For the other direction the algorithm must recover $I$ from the points. For $\Phi(I)$ itself we do not know how to do this, as we explain below. A small change to the points makes it immediate: we append coordinates that carry the instance, few enough that the tour lengths are not disturbed.

Number the vertices of $G_H$ from $0$ to $N-1$ in the order in which the construction produces them, let $w=\lceil\log_2N\rceil$, and write $I$ as a string of bits: $n$ and $m$ in $w$ bits each, then for each constraint its four indices in $w$ bits each and its sign in one bit. Cut the string into $N$ chunks of $w$ bits, the last ones filled with zeros. Let $s=\lceil2w/(\gamma D_1)\rceil$. For the vertex with number $v$ and image $p_v\in\{0,1\}^k$ under Step~4, let $p_v^+\in\{0,1\}^{sk+2w}$ consist of $s$ copies of $p_v$, then $v$ in binary, then the chunk with number $v$. We write $\Phi^+(I)$ for the set of these $N$ points.

\begin{lemma}[the instance in added coordinates]\label{lem:order}
Under the hypotheses of Proposition~\ref{prop:chain}:
\begin{enumerate}
\item[(a)] $\Phi^+$ is computable in randomised polynomial time, $s\le\lceil6/\gamma\rceil$, and the dimension $sk+2w$ is $O(\log N)$, with $s=1$ whenever $k\ge6w/\gamma$;
\item[(b)] $I$ is computable in polynomial time from the set $\Phi^+(I)$, in whatever order its points are given;
\item[(c)] the conclusion of Proposition~\ref{prop:chain} holds for $\Phi^+(I)$ with the same $\delta$ and with $\Lambda^+=(1+2\gamma)\frac{sD}{B+1}(BN+r\bar v)$ in place of $\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
The string has length at most $2w+m(4w+1)\le7mw$, and $N\ge738\,mr\ge1476\,m$, so it fits in the $Nw$ bits of the chunks; $n\le m<N\le2^w$, so every number written fits in $w$ bits. The points of $\Phi(I)$ are distinct, so $N\le2^k$ and $k\ge w$. In the construction of \cite{Trevisan00} $D=k/2$, so $D_1=kB/(2(B+1))\ge k/3\ge w/3$ for $B\ge2$; hence $2w/(\gamma D_1)\le6/\gamma$, and it is at most one when $k\ge6w/\gamma$. This is (a). For (b), $N$ is the number of points and gives $w$; the last $2w$ coordinates of each point are its number and its chunk; sorting by the numbers and joining the chunks gives the string. For (c), the Hamming distance between $p_u^+$ and $p_v^+$ is $s$ times that between $p_u$ and $p_v$, plus a number between $0$ and $2w$, and $2w\le s\gamma D_1\le s\gamma D$ by the choice of $s$. So the distance is between $(1-\gamma)$ and $(1+2\gamma)$ times $sD_1$ for adjacent vertices and $sD$ for the others. The proof of Proposition~\ref{prop:chain} now applies with $sD_1$, $sD$ and $2\gamma$ in place of $D_1$, $D$ and $\gamma$, because $2\gamma\le g/8$.
\end{proof}

From here on the family is $\Phi^+(I)$. The instance is now a function of the point set and not of the way it is presented, and Proposition~\ref{prop:chain} and the hardness statement above hold for it, since $\Phi^+$ is as easy to compute as $\Phi$. The lemma is a device: the added coordinates carry the instance by design, and the geometry of $\Phi(I)$ carries the gap. The question of substance is whether $I$ can be computed in polynomial time from the set $\Phi(I)$, without added coordinates. Adjacency in $G_H$ can be read from the distances, and the gadgets of Step 3 have bounded size and distinct shapes, so we expect that the cycles, their contacts and the equations can be read back from the graph, up to the names of the variables, which is all that detection needs. Writing such a procedure requires the edges of the gadgets of \cite{EK06}, which that paper gives in figures; we have not done it and leave it open.

With $I$ in hand every algorithm for planted noisy 4XOR applies to the family. The Kikuchi method at level $\ell$ detects the planted instances when $m\ge C\rho^{-2}n^2/\ell$ (\cite{SH26}; the earlier threshold of \cite{Schmidhuber25} is $C(n^2/\ell)\log n$). At this density the classical spectral algorithm runs in time $n^{\ell+O(1)}$ (\cite{SH26}, Theorem~2.2), and a second classical algorithm, in a model where each constraint is observed independently, runs in time $n^{D+3+o(1)}$ when $m\ge 10.7\,n^2/(\rho^2D)$, for $D$ a multiple of four up to $0.1\log n/\log\log n$ (\cite{Mao26}, Theorems~1.4 and~5.8), which is the same trade-off. The quantum algorithm uses $\binom n{\ell'}^{1/4}\ell'^{\,O(\ell')}n^{O(1)}$ gates, where $\ell'=4\lfloor\ell/4\rfloor$, and of order $\ell\log n$ qubits of workspace up to logarithmic factors, for fixed $\rho$ and $\ell^2\log n=o(n)$ (\cite{SH26}, Theorem~12.7; with the logarithm in the threshold and for even $k$ it is Theorem~72 of the arXiv version of \cite{Schmidhuber25}). This is $n^{\ell(1/4+o(1))}$ when $\log\ell=o(\log(n/\ell))$, for example when $\ell=n^{o(1)}$. We quote these statements. The threshold matters for the comparison. At the density $C(n^2/\ell)\log n$ the algorithm of \cite{Mao26} applies with $D$ of order $\ell/\log n$, and is far faster than $n^{\ell}$ as long as $\ell$ is at most of order $\log^2n/\log\log n$; this remark is ours. The comparison of $n^{\ell}$ with $n^{\ell/4}$ is therefore made at the threshold without the logarithm. In terms of the point sets: $N=\Theta(m)$ points in dimension $O(\log N)$, a constant relative gap in tour length by Proposition~\ref{prop:chain}, and detection in time $n^{\ell(1/4+o(1))}$ against $n^{\ell+O(1)}$, where $n$ is of order $\sqrt{N\ell}$ for fixed $\rho$. This is the right column of Figure~\ref{fig:planted} and its panel d. For $m$ below the satisfiability threshold of random 4XOR systems, which is a constant multiple of $n$ \cite{PittelSorkin16}, a random system is satisfiable with probability tending to one, so the null instances have tours as short as the planted ones and there is no gap; for $m\ge C\rho^{-2}n^2$ the level $\ell$ is a constant and both algorithms run in polynomial time.

\paragraph{Evidence for the classical cost.} The classical side of this comparison has support beyond the absence of a better algorithm, of a kind that is standard in average-case complexity. For planted noisy $k$XOR with fixed $k\ge3$, a uniformly random hidden assignment and each set of $k$ variables observed independently, the squared norm of the degree-$D$ likelihood ratio is $1+o(1)$ when $m=o(n^{k/2}/(D^{k/2-1}\rho^2))$ (\cite{Mao26}, Theorem~1.5 and Corollary~6.2); and with a fixed number $m$ of constraints, every statistic of degree $D\le n/(2k)$ in the signs, with coefficients that may depend arbitrarily on the supports of the constraints, has vanishing advantage in the same range (\cite{SH26}, Theorem~11.6); for refutation, sum-of-squares lower bounds on the same curve up to logarithms are in \cite{KMOW17}. Under the low-degree heuristic \cite{KWB22}, in which degree $D$ stands for time $n^{O(D)}$, this says that the trade-off of the Kikuchi method between $m$ and the level $\ell$ cannot be improved in order, so that the middle regime of panel d of Figure~\ref{fig:planted} is a hard phase for classical algorithms and not only an unexplored one. Since $\Phi$ is computable in polynomial time, the same holds for the family of point sets. Two limits apply. A low-degree bound is evidence and not a proof. Counterexamples to the heuristic exist for other ensembles, as \cite{SH26} discuss, and for $k$XOR itself when the noise rate tends to zero with $n$ (\cite{Mao26}, Theorem~1.6); and the spectral algorithms are not themselves shown to be statistics of sign degree of order $\ell$ \cite{SH26}. And the heuristic fixes the exponent only up to a constant factor: it does not separate time $n^{\ell}$ from time $n^{\ell/2}$, which is the difference between a quartic and a quadratic quantum saving, so the number four rests on the comparison with known algorithms alone. Since \cite{SH26} give the quantum algorithm for every $k\ge2$, at the threshold $m\ge C\rho^{-2}n^{k/2}/\ell^{k/2-1}$, Step~1 could be dropped and the chain started from planted 3XOR.

Four cautions belong with this statement. The family is planted 4XOR written as a travelling salesman problem, and any problem that receives an approximation-preserving reduction from 4XOR would serve as well; it says little about the geometry of tours. The saving is relative to the classical algorithms known: the classical algorithm of \cite{Gupta26} is quadratically faster than the one above when $k$ is a large constant, which leaves a quadratic quantum saving there, while for $k=4$ its authors state that the quartic comparison stands; and \cite{Hastings26} discusses how the comparison moves for the related tensor problem. For constant $\ell$ the classical algorithm is polynomial already, so a saving that is more than polynomial needs $\ell$ to grow with $n$. And the route does not reach the plane at a constant gap, by (ii) of Section~\ref{sec:planted}; whether a planar encoding exists at a gap that tends to zero, with the cost per violated constraint that the planar gadgets would impose, we do not know.

\section{A natural planted tour in high dimension, and why it is easy}\label{sec:natural}

The family of Section~\ref{sec:logdim} is hard because a hard problem was written into it. One may ask instead for a planted tour that arises naturally among random points. We propose one, show that it has a constant gap in dimension of order $\log N$, and show that it has no hard phase: it is detected by a polynomial of degree two and recovered by nearest neighbours.

\paragraph{The model.} Let $N\ge4$, $d\ge1$ and $0<\rho<\frac12$. Under the null distribution $x_1,\dots,x_N$ are independent standard Gaussian vectors of $\mathbb R^d$. Under the \emph{planted correlated tour} distribution, a Hamiltonian cycle $\pi$ on $\{1,\dots,N\}$ is drawn uniformly at random, with adjacency matrix $A_\pi$, and for each coordinate $j$ independently the vector $(x_1[j],\dots,x_N[j])$ is Gaussian with mean zero and covariance $I+\rho A_\pi$, which is positive definite because the eigenvalues of $A_\pi$ lie in $[-2,2]$. Equivalently, with independent standard Gaussian vectors $g_1,\dots,g_N$ placed around the cycle, the point at position $i$ is $\cos\theta\,g_i+\sin\theta\,g_{i+1}$, where $\sin2\theta=2\rho$. Every point is a standard Gaussian vector under both distributions, neighbours on the hidden tour have correlation $\rho$ in every coordinate, and all other pairs are independent. Distances are Euclidean.

\begin{proposition}[detection by a polynomial of degree two]\label{prop:deg2}
Let $T=\bigl\|\sum_{a=1}^Nx_a\bigr\|^2$, which is computed in time $O(Nd)$ and is a polynomial of degree two in the coordinates, and accept the planted hypothesis when $T\ge Nd(1+\rho)$. The probability of error is at most $8/(\rho^2d)$ under each hypothesis. In particular the planted correlated tour is detected with probability tending to one whenever $\rho^2d\to\infty$.
\end{proposition}

\begin{proof}
Each coordinate of $\sum_ax_a$ is Gaussian with mean zero and variance $N$ under the null and $\mathbf 1^{\!\top}(I+\rho A_\pi)\mathbf 1=N(1+2\rho)$ under the planted distribution, whatever $\pi$ is, and the coordinates are independent. So $T/N$ has the $\chi^2$ distribution with $d$ degrees of freedom under the null and $T/(N(1+2\rho))$ has it under the planted distribution. That distribution has mean $d$ and variance $2d$, and by Chebyshev's inequality the two errors are at most $2/(\rho^2d)$ and $2(1+2\rho)^2/(\rho^2d)\le8/(\rho^2d)$.
\end{proof}

\begin{proposition}[a constant gap, and recovery by nearest neighbours]\label{prop:nn}
Let $\varepsilon=2\sqrt{3\log N/d}+6\log N/d$ and suppose $\varepsilon<1$ and $\rho>2\varepsilon/(1+\varepsilon)$. With probability at least $1-1/N$ under each distribution: under the planted distribution the two nearest points of every point are its two neighbours on the hidden tour, the hidden tour is the unique optimal tour, and its length is at most $\Lambda=N\sqrt{2d(1-\rho)(1+\varepsilon)}$; under the null every tour has length at least $(1+\delta)\Lambda$, where
\[
1+\delta=\sqrt{\frac{1-\varepsilon}{(1-\rho)(1+\varepsilon)}}>1 .
\]
For $d\ge600\log N$ this holds for every $\rho\in[0.27,\frac12)$, and the hidden tour is found in time $O(N^2d)$.
\end{proposition}

\begin{proof}
For neighbours $a,b$ on the hidden tour the coordinates of $x_a-x_b$ are independent Gaussians of variance $2(1-\rho)$, and for every other pair, and for every pair under the null, of variance $2$. So $\|x_a-x_b\|^2$ is $2(1-\rho)$ or $2$ times a $\chi^2$ variable with $d$ degrees of freedom. Such a variable lies outside $[d-2\sqrt{dt},\,d+2\sqrt{dt}+2t]$ with probability at most $2e^{-t}$ \cite{LM00}; with $t=3\log N$ and a union over fewer than $N^2/2$ pairs, all of them lie in $[d(1-\varepsilon),d(1+\varepsilon)]$ with probability at least $1-1/N$. On that event, under the planted distribution neighbours on the tour are at squared distance at most $2d(1-\rho)(1+\varepsilon)$ and all other pairs at least $2d(1-\varepsilon)$, which is larger by the hypothesis on $\rho$; hence the two nearest points of each point are its tour neighbours. The length of any tour is the sum over the points of half the lengths of its two edges there, which is at least the sum of half the two smallest distances, with equality only for the hidden tour. Under the null every pair is at distance at least $\sqrt{2d(1-\varepsilon)}$. For $d\ge600\log N$, $\varepsilon\le0.152$ and $2\varepsilon/(1+\varepsilon)\le0.264$.
\end{proof}

So the planted correlated tour is a planted travelling salesman problem in the sense of Section~\ref{sec:planted}, with a constant gap in dimension of order $\log N$, and it sits in the same column of Figure~\ref{fig:planted} as the family of Section~\ref{sec:logdim}. It is solved in polynomial time, and a quantum algorithm can gain a polynomial factor at most. The condition of Proposition~\ref{prop:nn} is conservative. In single simulated instances with $N=1500$ and $\rho=0.3$, the two nearest points were the tour neighbours at every point for $d=1096$, where the proposition would ask for $\rho>0.49$; for $d=292$ they were not, but the hidden tour was still $6\%$ shorter than a lower bound on every tour of a null sample; for $d=73$ that lower bound no longer separated the two.

\paragraph{Where detection stops.} Proposition~\ref{prop:deg2} needs $\rho^2d\to\infty$, and we expect that no test succeeds when $\rho^2d\to0$, so that there is no regime in which detection is possible but hard. The evidence is a second-moment calculation that we have not made rigorous. The likelihood ratio $L$ of the planted against the null distribution has $\E_0L^2=\E_{\pi,\pi'}\det(I-\rho^2A_\pi A_{\pi'})^{-d/2}$ for two independent hidden cycles, and to first order in $\rho^2$ the exponent is $d\rho^2K$, where $K$ is the number of edges that the two cycles share. The law of $K$ tends to the Poisson law of mean $2$, which gives $\E_0L^2\approx\exp(2(e^{\rho^2d}-1))$: bounded when $\rho^2d$ is bounded, and tending to one when $\rho^2d\to0$. The terms of higher order count closed walks that alternate between the two cycles, and we have not bounded them. In simulation with $N=d=400$ and $200$ trials for each value, the test of Proposition~\ref{prop:deg2} erred in $0$, $3\%$, $27\%$ and $39\%$ of trials for $\rho^2d=36$, $9$, $1$ and $0.16$, averaging its two errors. Between $\rho^2d$ of order one and the threshold of Proposition~\ref{prop:nn}, which is $\rho^2d$ of order $\log N$, the structure is detectable but we do not claim a gap in tour length.

The picture agrees with what is known for a hidden Hamiltonian cycle with independent edge weights \cite{Bagaria20}, of which the Gram matrix of this model is a dependent version: the signal is quadratic in the hidden cycle, a spectral or linear statistic sees it, and there is no hard phase. A planted tour that is both natural and hard would have to hide its signal from statistics of degree two, as the family of Section~\ref{sec:logdim} does by construction.

\section{Random instances, for contrast}\label{sec:random}

Without a planted structure the points are $n$ independent random points of the unit square, and the questions are those of \cite{Shehab26}: how hard is it to find the optimal tour, and, as a second task, to estimate its length. We summarise what we have; the statements, the numerical evidence and a second phase diagram are in Appendix~\ref{app:random}, refinements in Appendix~\ref{app:refine} and proofs in Appendix~\ref{app:proofs}.

For points that are uniform within the cells of a grid of $N$ cells, the length of the optimal tour is $\beta\sqrt n\,A$ up to an error of order $\sqrt N$, where $A$ is the Bhattacharyya coefficient between the cell frequencies and the uniform distribution (Theorem~\ref{thm:id}; in expectation this is due to Hero et al.\ \cite{HCM03}). Estimating $A$ to relative accuracy $\delta$ costs of order $1/\delta^2$ classical queries to cell counts and of order $1/\delta$ queries in superposition, both tight on explicit families up to logarithms in the quantum case, and copies of the quantum state that encodes the counts give no saving in order over classical counts (Table~\ref{tab:overview}). A procedure that sees the points only through the counts has a mean square error at least the variance of the length given the counts, which is of order one for a single cell by a quoted theorem and in one simulation for a grid (Proposition~\ref{prop:floor}). Below that error, window queries would give the saving of Theorem~\ref{thm:snake} on random points if the optimal tour were determined locally, which is the open question of \cite{Shehab26}; our simulations give no evidence for it at the radii we could try (Proposition~\ref{prop:window} and the paragraph after it). For producing the tour we find no mechanism by which a quantum algorithm moves the regimes of \cite{Shehab26}, and quantum circuits that are local in the plane are subject to the same coupling range as classical local rules (Proposition~\ref{prop:local}).

So for random points, as for the planar planted family, the quantum saving we can prove is quadratic, and the one place where more might be had is tied to an open question about classical locality and not to a planted signal of high degree.

\begin{table}[!htbp]
\centering\small
\begin{tabular}{p{0.20\textwidth}p{0.25\textwidth}p{0.23\textwidth}p{0.20\textwidth}}
\toprule
access & classical cost & quantum cost & where\\
\midrule
counts of single cells & $(1-q)/(q\delta^2)$, tight & $\sqrt{(1-q)/q}/\delta$, tight up to logarithms & Theorems~\ref{prop:range}, \ref{thm:rangelow}, \ref{thm:coherent}\\
counts of rectangles of cells & $(\phi_X-q)\log N/(q\delta^2)$, tight up to $\log N$ & $\sqrt{(\phi_X-q)/q}\,\log N/\delta$, tight up to logarithms & Proposition~\ref{prop:rect}, Theorem~\ref{thm:rectlow}\\
cell labels of sampled points & between $N/\log N$ and $N/\delta^2$; $O(1/\delta^2)$ if smooth & the same, as a measurement of copies in the computational basis & Propositions~\ref{prop:classical}, \ref{prop:smooth}, \ref{prop:basis}\\
copies of $\ket{\nu_X}$ & & $\Theta\bigl((1-q)/(q\delta^2)\bigr)$, for $\delta$ in the range of Theorem~\ref{thm:low} & Theorems~\ref{thm:up}, \ref{thm:low}\\
nearest-neighbour queries & about $1/(q\delta^2)$, simulated & & Section~\ref{sec:numerics}\\
any access through the counts & \multicolumn{2}{p{0.48\textwidth}}{root mean square error at least the conditional standard deviation of the length, about $0.2$ in simulation} & Proposition~\ref{prop:floor}\\
windows of points & $n$ suffice; order $n/r^2$ needed on an explicit family, for $\varepsilon\le\frac1{100}$ & about $r\sqrt n/\varepsilon$ for absolute error $\varepsilon$, if the tour is local at radius $r$; on that family $\sqrt n/\varepsilon$, tight for fixed $r$ up to logarithms & Proposition~\ref{prop:window}, Theorem~\ref{thm:snake}\\
\bottomrule
\end{tabular}
\caption{Cost of estimating the coefficient $A$, and with it the tour length, to relative accuracy $\delta$ (additive accuracy for cell labels, absolute error for the last two rows); $q=A^2$ and $\phi_X$ is the fraction of occupied cells. ``Tight'' means matched by a lower bound for the worst counts in an explicit family, for small $\delta$ and a large grid; for rectangles the family has no empty blocks and $(\phi_X-q)/q\le0.029$. The quantum upper bounds, the theorem behind the quantum lower bounds and the lower bound for cell labels are quoted from the literature; the upper bounds for counts need a rough value of $q$ in advance. The lower bounds for counts and copies pass to the length when $n$ is large, for procedures that see the points through the counts (Proposition~\ref{prop:length}).}
\label{tab:overview}
\end{table}

\section{What is not shown}\label{sec:open}

\paragraph{Planted instances.} (a) Proposition~\ref{prop:chain} rests on three quoted theorems and on a degree bound read from figures. Lemma~\ref{lem:order} makes the instance readable from the point set by appending coordinates that carry it, which is by design; recovery from the points of $\Phi(I)$ without them is open. (b) In the sources of Section~\ref{sec:logdim} three things were not verified by us. The case analyses of \cite{EK06} that are carried by figures were not checked case by case. Theorem~1 of \cite{BK01} is proved there on paper for small sets and, for large ones, by a computer evaluation over a grid of parameters, which we did not repeat; the case of exactly one ninth of the contacts falls between its two lemmas. And the constants of the quoted theorems were not rederived. \cite{KS12} and \cite{KLS15} are not used in the proofs. (c) The comparison $n^{\ell}$ against $n^{\ell/4}$ is with the classical algorithms of \cite{SH26,Mao26}, at the threshold without a logarithm, and not with a lower bound. (d) The constants $738$, $12000$ and $96000$ follow from the quoted counts and are not optimised; the replication $r$ has no numerical value, the dimension $k$ has a constant of order $B^2/\rho^2$ times $10^{10}$, and the repetition in Lemma~\ref{lem:order} multiplies it by at most $\lceil6/\gamma\rceil$, and by one if $k\ge6\lceil\log_2N\rceil/\gamma$. (e) In the plane, only the family $\mathcal Z_n$ is classified. The classical lower bound is proved for $\varepsilon\le\frac1{100}$ only; parts (b) and (c) of Theorem~\ref{thm:snake} rest on quoted theorems; the bounds are for queries and a fixed window radius; and the remarks on other planted structures in Section~\ref{sec:plane} are not theorems. (f) Figure~\ref{fig:planted} is schematic. (g) For the planted correlated tour, the statement that detection is impossible when $\rho^2d\to0$ is a second-moment heuristic and not a theorem, the simulations are single instances or $200$ trials at one size, and we have no statement about the tour length between the two thresholds. (h) The numerical estimates of \cite{Fowler12,Babbush21} that the introduction quotes were not rederived.

\paragraph{Random instances.} The limits of each result are stated beside it; this section collects those that remain. (i) The lower bound of Proposition~\ref{prop:classical}(b) rests on a quoted theorem. The statement is Theorem~2 of \cite{VV11}; the lower bound on the probabilities and the closeness of fingerprints in total variation are taken from the full version \cite{VV10}, where the same statement is Theorem~1. That paper treats the numbers of elements at each probability as real numbers and states that the rounding does not matter in its range of parameters; we follow it. The condition $n\ge N^{3/2}\log N$ of that proposition comes from the rounding step and is probably not needed. We quote \cite{Ambainis02,Hamoudi21,Montanaro15,Driemel25,KooLee07} from their arXiv versions. (ii) The constants $6$, $14$, $C_\varepsilon$ and $1350$ are not optimised, and the factor $\tfrac12$ in the first display of Theorem~\ref{thm:fine} is four times the leading value given in its second display. Theorem~\ref{thm:lipfine} has no numerical test: the one smooth density we ran is outside its hypothesis. (iii) The lower bounds of Theorems~\ref{thm:rangelow} and~\ref{thm:rectlow} are for the worst counts in two particular families, for $\delta\le\kappa_0/32$ and grids with at least $\kappa_0^2/\delta^2$ occupied pairs or blocks; their constants are thousands of times smaller than those of the upper bounds, and the family for rectangles reaches only $(\phi_X-q)/q\le0.029$. We have no lower bound for neighbour queries, and the neighbour estimator is supported by simulation alone. Theorems~\ref{thm:coherent}(a) and~\ref{thm:rectlow}(c) are quoted, and Theorems~\ref{thm:coherent}(b) and~\ref{thm:rectlow}(b) rest on a quoted theorem whose constant is not explicit. Proposition~\ref{prop:length} carries the lower bounds to the length only for procedures that see the points through the counts. For densities that are smooth at the scale of the grid, cell labels already do as well in order as counting queries (Proposition~\ref{prop:smooth}). (iv) Preparing $\ket{\nu_X}$ from classical points costs time of order $n$, and a counting or neighbour query needs a search structure built from the stored points, so the savings are in queries and copies, not in end-to-end time. (v) For arbitrary counts the accuracy is limited to $\delta\gg\sqrt{N/n}$; for densities constant on blocks Theorem~\ref{thm:fine} lowers this to order $N/n+\sqrt{N_0/n}$. The condition $\delta\ge\tfrac32\sqrt{N/n}/A_0$ in Theorem~\ref{thm:low} comes from the rounding step of its proof. (vi) The floor of Proposition~\ref{prop:floor} is a bound on the mean square error. That it is of order one is a theorem only for a single cell, where it rests on a result that \cite{Chatterjee19} attributes to Rhee; for a grid it is one simulation with heuristic tours. (vii) For windows on random points we have neither the classical nor the quantum lower bound, and the upper bound is conditional on locality, which is open; Theorem~\ref{thm:snake}(b) and (c) rest on quoted theorems, the family is deterministic, so that Proposition~\ref{prop:floor} does not apply to it, and its part (b) needs $\varepsilon\le\sqrt n/300$. (viii) Section~\ref{sec:tour} contains no hardness result, and it does not cover quantum algorithms that are not local in the plane; we have not searched for a quantum algorithm that solves a window faster in the exponent.

\appendix

\section{Random instances: statements and numerical evidence}\label{app:random}

This appendix holds the results for random points that Section~\ref{sec:random} summarises. Figure~\ref{fig:phase} draws the costs of estimating the length, and Table~\ref{tab:overview} lists them.

\subsection{The length from the cell counts}\label{sec:identity}

Let $Q=[0,1]^2$ and let $g\ge1$ be an integer. Partition $Q$ into $N=g^2$ congruent squares (\emph{cells}) of side $s=1/g$. For a finite set $X\subset Q$ of $n$ points in general position (no point on a cell boundary, and an optimal tour that crosses the cell boundaries transversally and avoids the grid vertices, which holds with probability one for points with a density) write $n_c=|X\cap c|$ for the count in cell $c$, and $L(F)$ for the length of the shortest closed tour through a finite set $F$, with $L(F)=0$ when $|F|\le1$. Define the Bhattacharyya coefficient (or Hellinger affinity) between the cell frequencies $(n_c/n)$ and the uniform distribution on the cells, and its square,
\[
A(X)=\sum_c\sqrt{\frac{n_c}{n}\cdot\frac1N}=\frac{1}{\sqrt{nN}}\sum_c\sqrt{n_c},\qquad q(X)=A(X)^2 .
\]
We call $A$ the \emph{coefficient}. Note that $N^{-1/2}\le A\le1$, with $A=1$ exactly when all counts are equal, and that $\sum_c\sqrt{n_c/n}=\exp\bigl(\tfrac12H_{1/2}\bigr)$, where $H_{1/2}$ is the R\'enyi entropy of order $\tfrac12$ of the frequencies $(n_c/n)$.

Let $L_m$ denote the tour length of $m$ independent uniform points in $Q$, and let $\beta$ be the Beardwood--Halton--Hammersley constant \cite{BHH}. We use two facts about $L_m$: the mean converges, $\E L_m/\sqrt m\to\beta$ (the almost sure limit of \cite{BHH} together with the bound $L_m\le2\sqrt m+4.5$ of Lemma~\ref{lem:part} (Appendix~\ref{app:proofs})), and the variance is bounded, $V:=\sup_m\Var(L_m)<\infty$, which is Steele's theorem, proved with the Efron--Stein inequality \cite{Steele81}. Write
\[
\rho(m)=\bigl|\E L_m-\beta\sqrt m\bigr|,\qquad \rho(m)=o(\sqrt m),\qquad R(X)=s\sum_c\rho(n_c).
\]

\begin{lemma}[the mean, with a bounded error]\label{lem:rate}
For every $m\ge0$, $\ -10\le\E L_m-\beta\sqrt m\le14$. Hence $\gamma:=\sup_m\rho(m)\le14$ and $R(X)\le14\sqrt N$ for every $X$.
\end{lemma}

\begin{theorem}[length from the cell counts]\label{thm:id}
Let the counts $(n_c)$ be arbitrary and, given the counts, let the points of each cell be independent and uniform in that cell, independently across cells. Then for every $\kappa\in(0,1)$, with probability at least $1-\kappa$,
\[
\bigl|L(X)-\beta\sqrt n\,A(X)\bigr|\le6\sqrt N+R(X)+\sqrt{V/\kappa}.
\]
Moreover, for every $\varepsilon>0$ there is a constant $C_\varepsilon$, depending only on $\varepsilon$, with
\[
R(X)\le\varepsilon\sqrt n\,A(X)+C_\varepsilon\sqrt N .
\]
\end{theorem}

This covers $n$ independent points from any density that is constant on each cell, zero allowed. The relative error is at most $\varepsilon/\beta+(6+C_\varepsilon)\sqrt{N/n}/(\beta A)+o(1)$ for every $\varepsilon$, so it tends to zero whenever $n/N\to\infty$ with $A$ bounded below. No rate of convergence of $\E L_m$ is assumed.

\begin{remark}[the sharp form, and its sources]\label{rem:gamma}
By Lemma~\ref{lem:rate} the error in Theorem~\ref{thm:id} is at most $20\sqrt N+\sqrt{V/\kappa}$, with no condition on the counts. That $\E L_m-\beta\sqrt m$ is bounded in the plane is known, and Lemma~\ref{lem:rate} only makes the constant explicit. Alexander \cite[(1.3)]{Alexander94} proves $\beta n^{(d-1)/d}-C_1n^{(d-2)/(2(d-1))}\le\E L_n\le\beta n^{(d-1)/d}+C_2n^{(d-2)/d}$ for tours through $n$ uniform points in $[0,1]^d$, and notes that for $d=2$ the difference stays bounded; he reports from Rhee \cite{Rhee94} that for a Poisson number of points in the plane the difference lies between two \emph{positive} constants; removing the Poisson count costs a bounded amount, so the sign for a fixed number of points is not settled by this, and the value $0.6$ measured in Section~\ref{sec:numerics} is consistent with it. Koo et al.\ \cite[Theorems~1(i) and 2(i)]{KooLee07} state the same bound for edge weights $|x-y|^p$, and report it from Theorem~5.2 of \cite{Yukich98}. The upper half of the Poisson step in our proof is Theorem~7 of Karp \cite{Karp77}, who obtains $12$ where we obtain $6$ by passing to the limit in one step.  Alexander also quotes a Gaussian tail bound of Rhee et al.\ for planar tours, $\Pr(|L_n-\E L_n|>t)\le Ke^{-t^2/K}$, which would replace $\sqrt{V/\kappa}$ in our theorems by a multiple of $\sqrt{\log(1/\kappa)}$; we have not used it.
\end{remark}

\begin{remark}[earlier work]\label{rem:prior}
The statement of Theorem~\ref{thm:id} in expectation, for a density constant on the boxes of a grid, is not new. Hero et al.\ \cite[Proposition~1]{HCM03} bound $\bigl|\E L/n^{(d-p)/d}-\beta\int f^{(d-p)/d}\bigr|$ for a density $f$ constant on $m^d$ boxes and minimal-graph functionals with edge weights $|x-y|^p$, $1\le p\le d-1$, that satisfy an add-one bound; they verify that bound for spanning trees, and for tours it is Lemma~6 of \cite{KooLee07} (and the third step of our proof of Lemma~\ref{lem:rate}). Their proof cuts the cube into the boxes, uses that the points of a box are uniform given its count, and applies $\E(n_i/n)^\nu\le p_i^\nu$; in the plane the bound reads $\bigl|\E L-\beta\sqrt n\int\sqrt f\,\bigr|\le Cm$. Koo et al.\ \cite[Theorem~3]{KooLee07} extend it to $0<p<d$. The link between the normalised length and the R\'enyi entropy of order $(d-p)/d$, which is order $\tfrac12$ in the plane, is the starting point of \cite{HCM03}, where it is called known. Three things here are not in \cite{HCM03}, which we read in its April 2003 version. First, the cell counts enter there only inside expectations; the length of a sample is never compared with the counts of the same sample, which is what Theorem~\ref{thm:id} does and what makes the coefficient of a sample an estimate of its length. Second, their bound on the effect of the fluctuating counts is of first order, $\beta m/\sqrt n$ times the area of the support, that is $\sqrt{N/n}$ in relative terms; Theorem~\ref{thm:fine} (Appendix~\ref{app:refine}) gives the second-order value $\tfrac18JN/n$ with its constant. Third, their analysis of the fixed-partition approximation of Karp requires $p<d-1$ and so excludes tours in the plane.

One remark in \cite{HCM03} bears on what this paper can claim: that for smooth densities an estimator built from the sample points estimates $\int f^\alpha$ at the rate $t^{-1/2}$, which they attribute to Birg\'e et al.\ \cite{BM95}. In \cite{BM95} the estimator attaining that rate is constructed only for densities on the line (their Theorem~4); in dimension $d$ the paper proves the lower bound $t^{-4s/(4s+d)}$ for smoothness $s<d/4$ (their Theorem~3) and states the upper bound without proof. For the functional and the class of densities of this paper the claim is nevertheless true and elementary, and we prove it as Proposition~\ref{prop:smooth}: for a Lipschitz density bounded below, $O(1/\delta^2)$ classical cell labels give $\int\sqrt f$, and hence the length, to accuracy $\delta$, the same order as the number of counting queries in Theorem~\ref{prop:range}. The separation proved in Proposition~\ref{prop:classical} is therefore a statement about counts that are rough at the scale of the grid.
\end{remark}

We expect that the error of order $\sqrt N$ in Theorem~\ref{thm:id} cannot be improved for counts that are rough at the scale of the grid, but have no proof (Remark~\ref{rem:eighth} in Appendix~\ref{app:refine}). It can be when the density is constant on blocks of cells or Lipschitz; those refinements are in Appendix~\ref{app:refine}. No theorem of the main text depends on them; they locate the second row of Figure~\ref{fig:phase} and are used to read the simulations of Section~\ref{sec:numerics}.

\subsection{Estimating with counts}\label{sec:est}

We now ask what it costs to estimate the coefficient $A$, and with it the length, to relative accuracy $\delta$. Figure~\ref{fig:phase} collects the costs by kind of access and kind of input.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{tsp_quantum_input_phase_diagram.png}
\caption{The cost of estimating the tour length is set by the kind of access to the points. Each panel gives, schematically on logarithmic axes, the number of queries or copies needed to estimate the tour length to relative accuracy $\delta$; columns are kinds of access and rows kinds of input, the upper row drawn for $N=n^{1/3}$. Counts of single cells and of rectangles cost about $1/\delta^2$ classical queries and about $1/\delta$ queries in superposition (Theorems~\ref{prop:range}, \ref{thm:rangelow}, \ref{thm:coherent} and~\ref{thm:rectlow}, Proposition~\ref{prop:rect}); the two columns differ in the factors that the schematic does not resolve, $(1-q)/q$ against $(\phi_X-q)/q$ and $\log N$. Cell labels cost more only when the counts are rough at the scale of the grid (Propositions~\ref{prop:classical} and~\ref{prop:smooth}), and copies of the histogram state cost the same order as classical counts (Theorems~\ref{thm:up} and~\ref{thm:low}). Solid lines are proved here; dash-dot lines rest on quoted theorems; the dashed lines are the nearest-neighbour estimator of Section~\ref{sec:numerics}, supported by simulation only. The thin line repeats the classical cost of single-cell counts, and the shaded triangle is where it gains over cell labels. The grey region is accuracy finer than the identity supports: relative error $\sqrt{N/n}$ for arbitrary counts (Theorem~\ref{thm:id} with Lemma~\ref{lem:rate}) and $n^{-1/4}$ for Lipschitz densities bounded below on a grid of about $\sqrt n$ cells (Proposition~\ref{prop:lip}), in both cases for points uniform within cells or drawn from the density and $A$ bounded below. The heavy line at the right edge, relative accuracy $1/\sqrt n$, is the floor of Proposition~\ref{prop:floor}, in mean square, for procedures that see only counts; Section~\ref{sec:window} concerns what lies below it. Tightness is for the worst counts in explicit families, for small $\delta$ and large grids. Constants and logarithmic factors are not resolved; the dotted horizontal line is the cost $n$ of reading every point.}
\label{fig:phase}
\end{figure}

\subsubsection{Counting queries}\label{sec:counting}

\begin{theorem}[range counts suffice]\label{prop:range}
Let the counts $(n_c)$ be arbitrary and suppose a procedure may ask for the number of points of $X$ in any cell. Draw $t$ cells $c_1,\dots,c_t$ independently and uniformly, ask for their counts, and put $\check A=\sqrt{N/n}\cdot\frac1t\sum_{i=1}^t\sqrt{n_{c_i}}$. Then $\E\check A=A$ and $\Var(\check A)=(1-q)/t$, so $|\check A-A|\le\delta A$ with probability at least $1-\kappa$ as soon as $t\ge(1-q)/(\kappa\,q\,\delta^2)$.
\end{theorem}

The number of queries does not depend on $n$ or $N$. A query of this kind is an orthogonal range-counting query, the access of the sublinear geometric model of \cite{Driemel25}. There the weight of a Euclidean minimum spanning tree of $n$ arbitrary points is estimated to within a factor $1\pm\varepsilon$ with $\tilde O(\sqrt n)$ such queries (their Theorem~30), and $\Omega(n^{1/3})$ queries are shown to be necessary for any constant factor (their Lemma~32). That paper does not treat tours. For graphs of maximum degree $d$ with integer weights in $\{1,\dots,w\}$, given by adjacency lists, the weight of a minimum spanning tree is estimated to within $1\pm\varepsilon$ in time $O(dw\varepsilon^{-2}\log(w/\varepsilon))$, independent of the number of vertices \cite[Theorem~4]{Chazelle01}. Those bounds are for worst-case point sets. The number of queries in Theorem~\ref{prop:range} is free of $n$ because the points are uniform within cells, which is what Theorem~\ref{thm:id} uses; the lower bound of \cite{Driemel25} hides a structured gadget inside one cell. With Theorem~\ref{thm:id} and Lemma~\ref{lem:rate}, Theorem~\ref{prop:range} gives the tour length of points that are uniform within cells to within $\delta\,\beta\sqrt n\,A+20\sqrt N+\sqrt{V/\kappa}$, with probability at least $1-2\kappa$. The procedure needs $n$, which is one more range count, of the whole square.

\begin{theorem}[single-cell queries: a lower bound]\label{thm:rangelow}
Let $\kappa_0=2-\sqrt2$. Let $M\ge N'$ and $h\ge1$ be integers, $N=2M$, $n=2hN'$, and group the $N$ cells into $M$ fixed pairs. For $0\le j\le N'$ let $\mathcal X_j$ be the set of count vectors in which $M-N'$ pairs are empty, $j$ pairs hold the counts $(0,2h)$ and $N'-j$ pairs hold $(h,h)$, in any arrangement, and let $\mathcal X=\bigcup_j\mathcal X_j$. Every vector of $\mathcal X_j$ has $n$ points and coefficient $A=\sqrt\omega\,\bigl(1-j\kappa_0/(2N')\bigr)$, where $\omega=N'/M$ is the fraction of occupied pairs. Let $0<\eta\le\frac14$, $0<\delta\le\kappa_0/32$ and $N'\ge\kappa_0^2/\delta^2$. Any procedure that asks for the counts of $t$ cells, chosen adaptively and with randomness, and outputs $A$ within relative error $\delta$ with probability at least $2/3$ on every vector of $\mathcal X$ has
\[
t\ \ge\ \frac{\eta\,\kappa_0^2}{1110\,\delta^2\,\omega}.
\]
The vectors that force this have $j$ within $2\sqrt{N'}$ of $2\eta N'$ or of $(2\eta+8\delta/\kappa_0)N'$.
\end{theorem}

Write $q_0=\omega\,(1-\eta\kappa_0)^2$ for the value of $q$ at $j=2\eta N'$. With $\eta=\frac14$, $q_0=\omega\,(1-\kappa_0/4)^2$ takes values up to $0.73$ and the bound is $t\ge1/(17800\,q_0\,\delta^2)$. With $\omega=1$ and $\eta<\frac14$, $q_0=(1-\eta\kappa_0)^2$ lies between $0.7286$ and $1$ and the bound is $t\ge(1-q_0)/(3800\,\delta^2)$. So for every $q_0\in(0,1)$ of one of these two forms, every $\delta\le\kappa_0/32$ and every $N'\ge\kappa_0^2/\delta^2$ there are counts with $q$ near $q_0$ on which $(1-q_0)/(17800\,q_0\,\delta^2)$ single-cell queries are needed: Theorem~\ref{prop:range} is tight up to a constant for the worst counts with a given $q$, in this range of parameters. Three qualifications. The constant $17800$ is far from the $1$ of Theorem~\ref{prop:range} and we have not tried to narrow it. To choose $t$ in Theorem~\ref{prop:range} one needs a lower bound on $q$ in advance. And the bound is neither instance by instance nor for other queries than single cells; the next proposition shows that both matter.

\begin{proposition}[rectangles of cells: empty cells cost nothing]\label{prop:rect}
Suppose a procedure may ask for the number of points in any rectangle that is a union of cells. With at most $\log_2N+3$ such queries it can draw a cell $c$ with probability $n_c/n$ and learn $n_c$. For $t$ independent draws put $\breve A=\sqrt{n/N}\cdot\frac1t\sum_{i=1}^tn_{c_i}^{-1/2}$. Then $\E\breve A=A$ and $\Var(\breve A)=(\phi_X-q)/t$, where $\phi_X$ is the fraction of occupied cells; so $|\breve A-A|\le\delta A$ with probability at least $1-\kappa$ as soon as $t\ge(\phi_X-q)/(\kappa\,q\,\delta^2)$.
\end{proposition}

By the Cauchy--Schwarz inequality $q\le\phi_X\le1$, so per draw this is never worse than a uniform cell, though a draw costs about $\log_2N$ queries; and the estimate is exact when the occupied cells hold equal counts. On the vectors of Theorem~\ref{thm:rangelow} the fraction of occupied cells is $\phi_X=\omega\,(1-j/(2N'))$ and $(\phi_X-q)/q\le0.031$ whatever $\omega$ is, so the factor $1/\omega$ of that theorem disappears: what the lower bound for single cells measures at small $q$ is the cost of finding the occupied cells. The variance has the same form as that of the nearest-neighbour estimator of Section~\ref{sec:numerics}, which also samples points and not cells. The next theorem shows that, on counts without empty blocks, the proposition cannot be improved by more than the factor $\log N$ and a constant.

\begin{theorem}[rectangle queries: lower and upper bounds]\label{thm:rectlow}
Let $g$ be even and group the $N=g^2$ cells into $B=N/4$ blocks of $2\times2$ cells. Let $h\ge1$ and $n=4hB$. For $0\le j\le B$ let $\mathcal Y_j$ be the set of count vectors in which $j$ blocks hold $2h$ in the two cells of one diagonal and $0$ in the other two, either diagonal being allowed, and $B-j$ blocks hold $h$ in every cell, and let $\mathcal Y=\bigcup_j\mathcal Y_j$. Every vector of $\mathcal Y_j$ has $n$ points, $2h$ points in each row and each column of every block, and $A=1-j\kappa_0/(2B)$. Let $0<\eta\le\frac14$, $0<\delta\le\kappa_0/32$ and $B\ge\kappa_0^2/\delta^2$.
\begin{enumerate}
\item[(a)] Any procedure that asks for the counts of $t$ rectangles of cells, chosen adaptively and with randomness, and outputs $A$ within relative error $\delta$ with probability at least $2/3$ on every vector of $\mathcal Y$ has
$\ t\ge\eta\,\kappa_0^2/(4440\,\delta^2)$.
\item[(b)] If the rectangle counts are given by a unitary $O_\square\ket\square\ket b=\ket\square\ket{b\oplus n(\square)}$ and $2\eta B$ is an integer, any quantum procedure with the same guarantee uses $\Omega(\kappa_0\sqrt\eta/\delta)$ applications of $O_\square$, by \cite[Theorem~6]{Ambainis02}.
\item[(c)] For arbitrary counts, given $n$ and $\Delta_0\ge\sqrt{(\phi_X-q)/q}$, there is a quantum procedure that outputs $A$ within relative error $\delta$ with probability at least $1-\kappa$ using
\[
\tilde O\bigl(\max\{\Delta_0/\delta,1\}\log(1/\kappa)\log N\bigr)
\]
applications of $O_\square$ and its inverse. This is Corollary~5.1 of \cite{Hamoudi21} applied to $n_c^{-1/2}$ for a cell drawn with probability $n_c/n$; we quote it.
\end{enumerate}
\end{theorem}

On the vectors with $j=2\eta B$, $\phi_X=1-\eta$ and $0.085\,\eta\le\phi_X-q\le0.172\,\eta$. So (a) reads $t\ge(\phi_X-q)/(2300\,q\,\delta^2)$, against the $(\phi_X-q)/(\kappa q\delta^2)$ draws of about $\log_2N$ queries each in Proposition~\ref{prop:rect}; and (b) reads $\Omega\bigl(\sqrt{(\phi_X-q)/q}/\delta\bigr)$, against (c). With rectangle queries the cost is therefore of order $(\phi_X-q)/(q\delta^2)$ classically and $\sqrt{(\phi_X-q)/q}/\delta$ in superposition, the first up to $\log N$ and the second up to $\log N$ and the logarithms of (c), for the worst counts with a given $(\phi_X-q)/q$ in the range $(0,0.029]$ that this family reaches and for $\delta\le\kappa_0/32$. This is a quadratic saving in $\delta$ with no search in it. We have not constructed hard counts with larger $(\phi_X-q)/q$; blocks of more than four cells with equal row and column sums are the natural candidates. In (c) the procedure prepares, with $\log_2N+O(1)$ applications of $O_\square$, a state whose cell register, if measured, returns a cell with probability $n_c/n$.

\subsubsection{Cell labels of sampled points}

\begin{proposition}[the cost of cell-label samples]\label{prop:classical}
Consider procedures that see only $t$ independent cell labels, each drawn with probabilities $(n_c/n)$; this is what sampling $t$ points of $X$ and recording their cells returns, and what measuring $t$ copies of the histogram state of Section~\ref{sec:quantum} in the computational basis returns.
\begin{enumerate}
\item[(a)] Let $t_c$ be the number of labels equal to $c$ and $\tilde A=N^{-1/2}\sum_c\sqrt{t_c/t}$. Then with probability at least $1-\kappa$,
$\ |\tilde A-A|\le\sqrt{N/t}+\sqrt{2\ln(2/\kappa)/N}$. So $t=O(N/\delta^2)$ labels give additive accuracy $\delta\gg N^{-1/2}$.
\item[(b)] For every $\delta_0<\tfrac12\bigl(1-\tfrac1{\sqrt2}\bigr)\approx0.146$ there is $c_0>0$ such that, for $n\ge N^{3/2}\log N$ and $N$ large, every such procedure that outputs $A$ within $\pm\delta_0$ with probability at least $2/3$ for all counts $(n_c)$ uses $t\ge c_0N/\log N$ labels. This follows from the lower-bound construction of Valiant et al.\ \cite[Theorem~2]{VV11}, which we quote and do not reprove; the hard pair hides the two cases of Proposition~\ref{prop:basis} below.
\end{enumerate}
\end{proposition}

Compare Theorem~\ref{prop:range}: at constant accuracy $O(1)$ counting queries suffice, and every procedure that sees cell labels only uses at least $c_0N/\log N$ of them. This gap needs counts that are rough at the scale of the grid, as the next proposition shows.

\begin{proposition}[smooth densities: cell labels suffice]\label{prop:smooth}
Let $f\ge f_{\min}>0$ be $\Lambda$-Lipschitz on $Q$. Take $t$ independent points of density $f$, or their labels on any grid that refines a grid of $N_2$ cells, let $t_c$ be the number in cell $c$ of the coarse grid and $\tilde A'=N_2^{-1/2}\sum_c\sqrt{t_c/t}$. Then
\[
\E\Bigl|\tilde A'-\int_Q\sqrt f\,\Bigr|\ \le\ \frac{\Lambda^2}{4f_{\min}^{3/2}N_2}+\frac{N_2}{2\sqrt{f_{\min}}\,t}+\sqrt{\frac2t}.
\]
If $N_2$ can be taken within a constant factor of $\sqrt t$, which requires the grid of the labels to have a coarsening of about that size and is always possible when the grid may be chosen, the right side is $O(t^{-1/2})$. Then $t=O(1/\delta^2)$ labels give $\int\sqrt f$ to additive accuracy $\delta$ in expectation, and by Markov's inequality with any fixed probability, with a constant depending on $\Lambda$ and $f_{\min}$. The points must be independent draws from $f$; points of $X$ sampled without replacement are such draws when $X$ is itself a sample from $f$.
\end{proposition}

\subsubsection{Quantum states}\label{sec:quantum}

The coefficient is also an overlap of two quantum states. Define two unit vectors in $\mathbb{C}^N$,
\[
\ket{\nu_X}=\sum_c\sqrt{n_c/n}\,\ket c,\qquad \ket u=N^{-1/2}\sum_c\ket c ,
\]
the \emph{histogram state} of $X$ and the uniform superposition over cells. Then $A(X)=\braket{u}{\nu_X}$, and $q$ is the fidelity of the two states.

\begin{theorem}[copies: the same threshold]\label{thm:up}
Given $t$ copies of $\ket{\nu_X}$, measure each with the projector $\ket u\bra u$, which for $N$ a power of two is a Hadamard gate on each of the $\log_2N$ qubits followed by a test for the all-zero string (in general, any unitary taking $\ket u$ to a basis state), and let $\hat q$ be the fraction accepted. Then $\hat A=\sqrt{\hat q}$ satisfies $|\hat A-A|\le\delta A$ with probability at least $1-\kappa$ as soon as $t\ge(1-q)/(\kappa\,q\,\delta^2)$.
\end{theorem}

\begin{theorem}[copies are necessary]\label{thm:low}
Let $\ket{\nu_0}$ be a histogram state with overlap $A_0=\cos\varphi_0\in(0,1)$ and $q_0=A_0^2$, and let
\[
\frac{3}{2}\cdot\frac{\sqrt{N/n}}{A_0}\ \le\ \delta\ \le\ \min\Bigl\{\frac14,\ \frac{\varphi_0\tan\varphi_0}{18},\ \frac{\tan\varphi_0}{15}\Bigr\}.
\]
There is a histogram state $\ket{\nu_1}$ with the same $n$ and $N$ such that any measurement on $t$ copies whose output is within relative error $\delta$ of the overlap with probability at least $2/3$, on both $\ket{\nu_0}$ and $\ket{\nu_1}$, has
\[
t\ \ge\ \frac{1-q_0}{1350\,q_0\,\delta^2}.
\]
\end{theorem}

Theorems \ref{thm:up} and \ref{thm:low} agree up to the constant: estimating the overlap to relative accuracy $\delta$ takes $\Theta\bigl((1-q)/(q\delta^2)\bigr)$ copies, independently of $N$. The range of $\delta$ allowed in Theorem~\ref{thm:low} is empty when $A_0$ is close to $1$ and $n/N$ is not large. The lower bound is proved for the overlap; Proposition~\ref{prop:length} carries it to the length when $n$ is large.

The threshold of Theorem~\ref{thm:up} is that of Theorem~\ref{prop:range}, so copies of the histogram state save nothing in order over classical counting queries. They do save a constant: to leading order $\Var(\hat A)=(1-q)/(4t)$, a quarter of $\Var(\check A)$, because $\hat A$ is the square root of a binomial frequency; the bound $|\hat A-A|\le|\hat q-q|/A$ used for Theorem~\ref{thm:up} gives this factor away. That copies give no saving in order agrees with Theorem~6.6 of Hamoudi \cite{Hamoudi21}, which shows that a mean cannot be estimated from copies of a state encoding the distribution with fewer copies, in order, than classical samples. Where the copies do gain is against cell labels, which is what a measurement in the computational basis returns. A saving beyond a constant needs the counts as an oracle that can be queried in superposition.

\begin{theorem}[cell counts in superposition]\label{thm:coherent}
Let the cell counts be given by a unitary $O\ket c\ket b=\ket c\ket{b\oplus n_c}$.
\begin{enumerate}
\item[(a)] Given $q_0\le q(X)$, and given $n$, there is a quantum procedure that outputs $A$ within relative error $\delta$ with probability at least $1-\kappa$ using $\tilde O\bigl(\sqrt{(1-q_0)/q_0}\;\delta^{-1}\log(1/\kappa)\bigr)$ applications of $O$ and its inverse, where $\tilde O$ hides logarithmic factors. This is Corollary~5.1 of Hamoudi \cite{Hamoudi21}, applied to the random variable $\sqrt{n_c}$ for a uniform cell $c$; we quote it and do not reprove it.
\item[(b)] In the setting of Theorem~\ref{thm:rangelow}, with $2\eta N'$ an integer, any quantum procedure that outputs $A$ within relative error $\delta$ with probability at least $2/3$ on every vector of $\mathcal X$ uses $\Omega\bigl(\kappa_0\,\delta^{-1}\sqrt{\eta/\omega}\,\bigr)$ applications of $O$. This follows from the adversary bound of Ambainis \cite[Theorem~6]{Ambainis02}, which we quote.
\end{enumerate}
\end{theorem}

For (a), the uniform superposition over cells is prepared without a query, the comparison and rotation oracles that \cite{Hamoudi21} assumes each cost two applications of $O$, and the ratio of the standard deviation of $\sqrt{n_c}$ to its mean is $\sqrt{(1-q)/q}$. An earlier estimator of Montanaro \cite[Theorem~6]{Montanaro15} achieves relative error $\delta$ with $\tilde O(B/\delta)$ uses when the second moment is at most $B$ times the squared mean, which here is $\tilde O(1/(q\delta))$ and is weaker in $q$. The bound in (b) is the square root of the bound in Theorem~\ref{thm:rangelow}, up to the constant: $\Omega(1/(\delta\sqrt{q_0}))$ for $q_0\le0.73$ and $\Omega(\sqrt{1-q_0}/\delta)$ above. So (a) and (b) agree up to logarithms when the $q_0$ supplied in (a) is within a constant factor of the truth, in both $q$ and $1-q$. With Theorems~\ref{prop:range} and~\ref{thm:rangelow}, the cost of cell-count access is of order $(1-q)/(q\delta^2)$ queries classically and $\sqrt{(1-q)/q}/\delta$ in superposition, up to logarithms, for the worst counts with a given $q$ and in the range of $\delta$ and $N'$ of Theorem~\ref{thm:rangelow}. Part of this quadratic saving is a saving in search: the factor $1/\sqrt\omega$ in (b) is the cost of finding the occupied cells, which Proposition~\ref{prop:rect} removes classically with rectangle queries. Theorem~\ref{thm:rectlow} gives the comparison for rectangle queries, where the saving is in $\delta$ alone.

\begin{proposition}[the lower bounds hold for the length]\label{prop:length}
Let $\mathcal C$ be a set of count vectors on $N$ cells with $n$ points each and coefficient at least $A_{\min}$, let $0<\delta\le1$ and suppose
\[
n\ \ge\ \Bigl(\frac{3\,(20\sqrt N+\sqrt{12V})}{\delta\,\beta\,A_{\min}}\Bigr)^2 .
\]
Consider a procedure whose output is conditionally independent of the points given the counts, as is the case for queries to counts of cells or of rectangles of cells, classical or in superposition, and for measurements of copies of $\ket{\nu_X}$. Suppose that for every count vector in $\mathcal C$, with the points uniform in their cells, it outputs $\hat L$ with $|\hat L-L(X)|\le\frac\delta3L(X)$ with probability at least $3/4$. Then $\hat L/(\beta\sqrt n)$ is within relative error $\delta$ of $A$ with probability at least $2/3$ for every count vector in $\mathcal C$. Hence the lower bounds of Theorems~\ref{thm:low}, \ref{thm:rangelow}, \ref{thm:coherent}(b) and~\ref{thm:rectlow}(a),(b) hold for such procedures in this form, when $n$ is this large on the vectors concerned: a procedure that gives the length to relative accuracy $\delta'$ with probability $3/4$ needs the number of queries or copies stated there for $\delta=3\delta'$.
\end{proposition}

In the families of Theorems~\ref{thm:rangelow} and~\ref{thm:rectlow} the condition is met by taking $h$ large, which changes neither the bounds nor their proofs. A procedure that also sees the points is not covered.

\begin{proposition}[the computational basis is the wrong basis]\label{prop:basis}
Let $N$ be even and divide $n$. Consider the state with $n_c=n/N$ in every cell ($A=1$), and the states with $n_c=2n/N$ on a set $S$ of $N/2$ cells and $0$ elsewhere ($A=1/\sqrt2$), with $S$ uniformly random. Any procedure that measures every copy in the computational basis and tells the two cases apart with error at most $1/3$ uses $t\ge0.47\sqrt N$ copies. The measurement of Theorem~\ref{thm:up} does it with $t=2$.
\end{proposition}

By Theorem~\ref{thm:id} the two cases have tour lengths $\beta\sqrt n(1+o(1))$ and $\beta\sqrt{n/2}\,(1+o(1))$ when $n/N\to\infty$, a difference of $29\%$.

\subsection{What the counts cannot tell}\label{sec:floor}

Every procedure above sees $X$ through its cell counts, and every cost above is for accuracy coarser than the error of Theorem~\ref{thm:id}. Two different limits lie beyond.

\begin{proposition}[a floor for count access]\label{prop:floor}
Let the points be uniform in their cells given the counts, and let $T$ be the output of a procedure that, together with its own randomness, is conditionally independent of the points given the counts. Then
$\ \E\,(T-L(X))^2\ge\E\,\Var\bigl(L(X)\mid(n_c)\bigr)$, and for $N=1$ and fixed $n$ the right side is $\Var(L_n)$.
\end{proposition}

\begin{proof}
Given the counts, $T$ and $L(X)$ are independent, so $\E[(T-L)^2\mid(n_c)]=\E[(T-\E[L\mid(n_c)])^2\mid(n_c)]+\Var(L\mid(n_c))$.
\end{proof}

The variance of $L_n$ is bounded above \cite{Steele81}, and Chatterjee \cite{Chatterjee19} reports that Rhee \cite{Rhee91} proved a lower bound of the same order for uniform points in the square. So for $N=1$ the floor is a root mean square error of order one, a relative error of order $1/\sqrt n$; the proposition bounds the mean square and does not say how often the error is that large. On LKH tours of $n=300$ points, which are not certified optimal but whose run-to-run standard deviation is $0.02$, the standard deviation of the length is $0.24\pm0.03$ over $30$ uniform instances, and $0.20\pm0.03$ over $30$ instances that share one vector of counts on $36$ cells; there the coefficient accounts for a standard deviation of only $0.05$. So most of the fluctuation of the length is invisible to the counts. The floor is a property of the access: more queries, more copies or queries in superposition do not lower it.

The error $20\sqrt N$ of Theorem~\ref{thm:id} is a limit of another kind. Given the counts, $\E[L\mid(n_c)]$ is a function of the counts, and Theorem~\ref{thm:id} says that $\beta\sqrt n\,A$ is within $20\sqrt N$ of it, up to the fluctuation. A procedure that reads the counts could in principle evaluate that function, so relative accuracy between $\sqrt{N/n}$ and $1/\sqrt n$ is not excluded for count access; it is out of reach of the coefficient alone. Theorem~\ref{thm:fine} in Appendix~\ref{app:refine} closes part of this band when the density is constant on blocks, and what is missing in general is the boundary term of each cell, the constant by which $\E L_m$ exceeds $\beta\sqrt m$. A simulation shows how far a correction computed from the counts can go. On $24$ instances of about $288$ points with equal counts in the occupied cells of a $6\times6$ grid and varied sets of occupied cells (random sets of $12$, $18$ and $27$ cells, a checkerboard, a half and the full square; LKH tours), $L-\beta\sqrt n\,A$ lies between $0.12\sqrt N$ and $0.36\sqrt N$, some fifty times below the proved $20\sqrt N$, and a fit gives $0.40+0.16$ times the perimeter of the occupied region with $R^2=0.54$: the scatter about the fit is $0.31$, against $0.45$ without it. So the perimeter accounts for about half of the variation of the error and is not a law, the error per unit of perimeter ranging from $0.17$ to $0.30$ across the layouts. Below the floor a procedure needs the points themselves; Section~\ref{sec:window} takes that up.

\subsection{Below the floor: windows of points}\label{sec:window}

Window queries are defined in Section~\ref{sec:plane}. Reading all $n$ points gives $L$ exactly. Whether fewer queries can go below the floor depends on the access, and we consider the one that the classification of \cite{Shehab26} suggests. Let $f_r(i)$ be half the total length of the two edges at $X_i$ in the optimal tour of that window, which is the window rule of \cite{Shehab26}, and let $\tilde L_r=\sum_if_r(i)$. Each edge of a tour is counted at its two ends, so $\tilde L_r=L(X)$ whenever the window rule returns the edges of the optimal tour at every point; by the definition of the coupling range $r^\ast_n$ in \cite{Shehab26} this has probability at least $1-1/\log n$ when $r\ge r^\ast_n$.

\begin{proposition}[windows: all of them classically, about $\sqrt n$ in superposition]\label{prop:window}
Let $r\ge1$ and $0<\varepsilon\le1$.
\begin{enumerate}
\item[(a)] The $n$ window queries give $\tilde L_r$ exactly. A classical procedure that makes $t$ window queries at distinct uniformly random indices and outputs $\frac nt\sum_jf_r(i_j)$ has mean $\tilde L_r$ and variance at most $2r^2(n-t)/t$.
\item[(b)] If window queries can be made in superposition over the index, there is a quantum procedure that outputs $\tilde L_r$ within absolute error $\varepsilon$ with probability at least $1-\kappa$ using $\tilde O\bigl(r\sqrt n\,\varepsilon^{-1}\log(1/\kappa)\bigr)$ window queries. This is Theorem~4.2 of \cite{Hamoudi21} applied to $f_r(i)$ for a uniform index $i$; we quote it.
\end{enumerate}
\end{proposition}

So if the optimal tour is local, in the sense that $r^\ast_n$ is polylogarithmic, the length can be estimated below the floor, to any fixed absolute error, from about $\sqrt n$ window queries in superposition, where the bound in (a) guarantees the classical estimator only for $t\ge n/(1+\varepsilon^2/(2r^2))$, nearly all of them; we do not know its true variance. Whether the optimum is local is the open question of \cite{Shehab26}, whose numerical evidence is that the error of the window rule decays slowly; the saving here is conditional on it, and it is the one place in this paper where a quantum procedure would do something that the classical ones we know cannot. Three things are not shown for random points. We have no classical lower bound: we expect that a procedure which leaves $k$ of the $n$ points unseen is left with a variance of order $k/n$, so that a fixed absolute error below the floor needs a constant fraction of the points, but we have not proved it. On LKH tours of one instance of $300$ points, hiding $30$ points and redrawing them leaves a standard deviation of $0.11\pm0.015$ in the length, and hiding $100$ leaves $0.14\pm0.02$, against $0.24$ when all are redrawn; the run-to-run standard deviation of the heuristic, measured by solving six instances six times each in different point orders, is $0.02$, so these are properties of the instances. The variance left is not proportional to $k$: hiding a tenth of the points leaves about a fifth of the variance. That supports the expectation that most points must be seen, and not its precise form. We have no quantum lower bound either. And each quantum query must compute the optimal tour of a window reversibly, in time $2^{O(r)}$ by the algorithm cited in \cite{Shehab26}, so the count of queries is not a count of time.

On the family $\mathcal Z_n$ of Theorem~\ref{thm:snake}, whose optimal tours are local by construction, both missing lower bounds are proved.

\paragraph{The window rule on random points.} For random points we measured how close the window sum comes. On two instances of $1000$ uniform points, with the best of three LKH tours as reference and $150$ sampled points in each, the window rule returns both edges of the reference tour at $33\%$ of the points at radius $1.5$, at $50\%$ at radius $3$ and at $67\%$ at radius $6$, where a window holds about $98$ points. The error of the window sum, estimated as $n$ times the mean of $f_r(i)-f(i)$ over the sample, is $+2.2\pm0.4$ at radius $1.5$, $+1.0\pm0.3$ at radius $3$, and $+0.2\pm0.2$, $+0.3\pm0.3$ and $0.0\pm0.3$ at radii $4$, $5$ and $6$. So from radius $4$ the sum shows no bias that this sample can resolve, although a third of the points are still wrong: their errors largely cancel. They do not vanish, however. The root mean square error per point at radius $6$ is $0.14/\sqrt n$, and if the errors at different points were independent they would add up to about $0.14$ in the sum, which is not clearly below the floor of $0.2$. Three cautions: the reference tours are heuristic, and near-optimal tours differ in many edges, which lowers the measured agreement; the sample cannot resolve a bias below about $0.5$; and radius $6$ is the largest we tried. At these radii, then, we have no evidence that the window sum goes below the floor on random points, which is consistent with the slow decay reported in \cite{Shehab26}. The quantum saving of Proposition~\ref{prop:window} for random points needs larger radii, or a proof of locality.

\subsection{Producing the tour}\label{sec:tour}

The subsections above estimate the length. The classification in \cite{Shehab26} is about finding tours, and none of it is an obstruction to algorithms: it shows that one route to hardness is closed and gives a condition under which the problem is easy. We record what that implies for quantum algorithms. Nothing in this section is a new hardness result.

\emph{Approximate tours.} Theorem~1 of \cite{Shehab26} shows that no overlap-gap property holds at relative excess $\varepsilon\ge C/\log n$, with a polynomial-time classical algorithm as witness, and its Theorem~2 shows the same at every $\varepsilon$ if one resampled point changes few edges of the optimum. Where a classical algorithm runs in polynomial time a quantum algorithm can gain at most a polynomial factor, and where there is no overlap gap the stability arguments that turn one into lower bounds have nothing to start from, for quantum algorithms as for classical ones. We have not checked which classes of quantum algorithms those arguments have been extended to.

\emph{Exact tours.} Theorem~3 of \cite{Shehab26} solves the problem exactly in time $n\,2^{O(r^\ast_n)}$, where $r^\ast_n$ is the radius, in units of the mean spacing, beyond which the optimal tour of the points in a window agrees with the global optimum at the window's centre, at every point at once. The algorithm solves $n$ windows of $O(r^2)$ points each. A quantum computer can replace the solver of a window and nothing else, since the output has $n$ edges; so the time becomes $n\,T_Q(r^\ast_n)$ with $T_Q(r)\le2^{O(r)}$ the quantum time for a window, and the three cases of that theorem (polynomial time if the window error decays exponentially, quasi-polynomial if as a stretched exponential, no gain over the worst case if as a power law) keep their form unless $T_Q$ is of smaller order than $2^{O(r)}$ in the exponent. We know of no such quantum algorithm for planar instances and have not searched for one. The radius $r^\ast_n$ is a property of the instance and not of the machine.

\begin{proposition}[local procedures, classical or quantum]\label{prop:local}
Call a procedure \emph{local of radius $r$} if its internal randomness is independent of the instance and the distribution of the two tour edges it outputs at a point $x$ of the instance depends on the instance only through the points within distance $r$ of $x$, distances being in units of the mean spacing as in \cite{Shehab26}. For such a procedure the probability of a wrong answer at $x$ is at least
\[
\pi_r(x)=1-\E\Bigl[\sup_e\Pr\bigl(T^\ast(x)=e\,\big|\,X\cap D(x,r)\bigr)\Bigr],
\]
where $T^\ast(x)$ is the pair of edges of the optimal tour at $x$, $e$ ranges over pairs of edges at $x$ and $D(x,r)$ is the disc of radius $r$ about $x$. The expected number of points with a wrong answer is at least $\sum_x\pi_r(x)$, and $\pi_r(x)$ is at most the error probability of the window rule of \cite{Shehab26} with a disc of radius $r$. By exchangeability $\pi_r(x)$ is the same for every point of the instance up to its position in the square.
\end{proposition}

\begin{proof}
Given the points of the window, the output at $x$ is independent of the rest of the instance, so it equals $T^\ast(x)$ with conditional probability at most $\sup_e\Pr(T^\ast(x)=e\mid X\cap D(x,r))$. Take expectations and sum over $x$. The window rule is one local procedure of radius $r$.
\end{proof}

A quantum circuit of depth $d$ whose qubits sit at positions in the square, whose gates do not depend on the instance and act on qubits within distance $\ell$ of each other, whose input at a qubit depends on the points within distance $\ell$ of it, and whose output for $x$ is read from qubits within distance $\ell$ of $x$, is local of radius $(d+2)\ell$: the reduced state of those qubits depends only on the gates and inputs in their backward light cone. Measurements in mid-circuit whose results are sent over long distances are excluded; an initial entangled state that does not depend on the instance is allowed. Proposition~\ref{prop:local} therefore says that such circuits are subject to the same coupling range as classical local rules: the expected number of points at which they are wrong is at least $\sum_x\pi_r(x)$ at $r=(d+2)\ell$, and they output the whole optimal tour with probability at most $1-\max_x\pi_r(x)$. The proposition does not make that probability small when the sum is large, since the errors at different points may be correlated. Whether $\pi_r$ decays exponentially or as a power law is the open question of \cite{Shehab26}, where the numerical evidence is that the window rule's error decays slowly; we add nothing to it. Quantum algorithms that are not local in the plane, among them variational circuits built on an encoding of tours as permutations, are not covered.

\subsection{Numerical evidence}\label{sec:numerics}

Table~\ref{tab:num} compares $\beta\sqrt n\,A(X)$, with $\beta=0.7124$, to tour lengths from the LKH heuristic \cite{Helsgaun00}, which are not certified optimal, on six instances with $n=2000$.

\begin{table}[!htbp]
\centering
\begin{tabular}{lcccc}
\toprule
density & $g=1$ & $g=8$ & $g=32$ & copy noise\\
\midrule
uniform & 0.976, 0.988 & 0.972, 0.984 & 0.878, 0.888 & 0.1\%\\
constant on $4\times4$ blocks & 1.062, 1.060 & 0.973, 0.972 & 0.840, 0.838 & 0.7\%\\
$\propto(0.1+x)^2(0.1+y)^2$ & 1.219, 1.204 & 0.982, 0.970 & 0.824, 0.820 & 1.2\%\\
\bottomrule
\end{tabular}
\caption{Ratio of $\beta\sqrt n\,A(X)$ to the LKH tour length for two instances of each density, at three grid sizes, and the relative standard deviation of the estimate from $t=1000$ simulated copies at $g=8$.}
\label{tab:num}
\end{table}

At $g=8$ the identity holds to within $3\%$ and sits low by about the boundary term (on the uniform instances $L/\sqrt n$ is $0.72$ to $0.73$). Ignoring the density ($g=1$) overestimates by $6\%$ and $20$--$22\%$. At $g=32$, with about two points per cell, the error term of Theorem~\ref{thm:id} is no longer small against $\beta\sqrt n$. The copy noise agrees with $\sqrt{(1-q)/(4qt)}$.

\paragraph{The partition lemma on tours.} Lemma~\ref{lem:part} was tested directly. With exact tours (dynamic programming) on $900$ sets of $6$, $9$ and $11$ points, in five layouts that include points crowded at a grid vertex and points alternating across a grid line, and grids of $4$, $9$ and $16$ cells, both inequalities hold in every case; the difference $\sum_cL(X\cap c)-L(X)$ reaches at most $0.065$ of the upper bound and $0.33$ of the lower one. With LKH tours on the $33$ instances of the paragraph on scaling below and grids of $4$ to $1024$ cells ($165$ cases; cells of at most eight points solved exactly), both hold in every case, and the difference divided by $\sqrt N$ lies between $-0.43$ and $0.62$, against the proved $-(2+4.5/\sqrt N)$ and $6$. Where cells hold at least seven points it is $0.39\pm0.13$ ($114$ cases), so the constant $6$ is about ten times larger than what these instances need. LKH tours are not certified optimal; the smallest margin to either bound is a fifth of the tour length, far more than any plausible error of the heuristic.

\paragraph{Neighbour queries cost the same order as counting queries.} The lower bound of Proposition~\ref{prop:classical}(b) is for procedures that see labels of sampled points only. A classical procedure that can also ask for the distance $D_i$ from a sampled point to its nearest neighbour in $X$ does not need the grid. In a cell with $n_c$ points the nearest-neighbour distance is about $1/(2\sqrt{n_cN})$, so the mean of $D_i$ over the points of $X$ is about $A(X)/(2\sqrt n)$, and $2\sqrt n$ times the mean of $t$ sampled distances estimates $A(X)$. To leading order its relative standard deviation is $\sqrt{(4\phi_X/(\pi q)-1)/t}$, where $\phi_X$ is the fraction of occupied cells; this is $0.52/\sqrt t$ for equal counts and never involves $N$. We have not proved this; a simulation agrees with it. On three kinds of counts (equal in all cells; equal in a random half of the cells, the hard pair of Proposition~\ref{prop:basis}; lognormal with $30\%$ of cells empty), with $N=256$ and $1024$ and $8$, $32$ and $128$ points per cell, the estimate over all points is high by between $0.03$ and $0.18$ times $(N/n)^{1/2}$ in relative terms, the same order as the error of Theorem~\ref{thm:id}, and the relative standard deviation per query is $0.50$ to $0.54$ on the first two kinds and $0.78$ to $0.81$ on the third, against predicted $0.52$ and $0.79$ to $0.82$. For $5\%$ accuracy at one standard deviation that is about $100$ to $120$ and $250$ queries, against $(1-q)/(4q\cdot0.05^2)$, that is $0$, $100$ and $80$ to $93$ copies. So with neighbour access the cost is of the same order $1/(q\delta^2)$ as for counting queries and copies, for rough counts as well; those two are cheaper by the factor $1-q$, which matters when the counts are nearly equal, and by constants. Without neighbour access the same statistic computed inside a sample of $t$ points (nearest neighbours among the sampled points, scaled by $2\sqrt t$) cannot tell the two cases of Proposition~\ref{prop:basis} apart at $t=N/16$ (it returns $1.02$ to $1.16$ in both, with standard deviation $0.06$ to $0.16$), separates them at $t=N$, and is within $4\%$ of $A$ only at $t=16N$, in line with the lower bound of order $N/\log N$. A neighbour query needs the stored point set with a search structure, as do a counting query and the preparation of $\ket{\nu_X}$.

\paragraph{Scaling.} A second set of $33$ instances, with $n=500$, $1000$, $2000$ (three per density) and $4000$ (two per density), separates two contributions to the error (Figure~\ref{fig:scaling}). On the coarsest valid grid the estimate is low by $0.85/\sqrt n$ on uniform instances, that is $L-\beta\sqrt n\approx0.62$, with no clear trend in $n$ (the coefficient of $1/\sqrt n$ is $0.99$, $0.82$, $0.74$ and $0.85$ at the four sizes); this is the boundary term, and it lies well inside the interval $[-10,14]$ of Lemma~\ref{lem:rate}. Refining the grid adds a further shortfall that, on the uniform instances, depends on the number of points per cell alone across all four sizes: $1.7\%$ at $7.8$ points per cell, $0.75$--$0.77\%$ at $15.6$ and $0.15$--$0.19\%$ at $62.5$. The block-constant instances follow the same curve but sit higher where cells are sparse ($2.6$--$2.7\%$ at $7.8$, $1.1\%$ at $15.6$, $0.21\%$ at $62.5$). This is the count term of Theorem~\ref{thm:fine}. For uniform points its leading value is $\tfrac18N/n$ in relative terms (Remark~\ref{rem:eighth}), and the measured shortfall times the number of points per cell is $0.097\pm0.038$ over the $38$ uniform cases with at least seven points per cell; the proved bound is $\tfrac12N/n$. A direct simulation of the counts alone, with no tours, at $n=10^3$, $10^4$ and $10^5$ gives a mean of $\beta\sqrt n(A_{N_0}-A_N)$ within $1\%$ of the leading value $\frac{\beta J}{8}(1-N_0/N)N/\sqrt n$ once there are about forty points per cell and $N\ge64N_0$, for both the uniform and the block-constant density ($J=1.24$), and always below the bound. The accuracy available from the coefficient is therefore about $\max\{0.85/\sqrt n,\ \tfrac18JN/(nA)\}$.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{tsp_overlap_error_scaling.png}
\caption{The error of the identity has a boundary part and a grid part. (a) $\beta\sqrt n\,A(X)$ relative to the LKH tour length against the number of cells, uniform instances, means over instances: flat at about $-0.85/\sqrt n$ until the cells hold fewer than about ten points. (b) The extra shortfall caused by refining the grid, against points per cell; filled markers are uniform instances and open markers block-constant ones, with marker shape and shade giving $n$ as in (a). The dashed line is the bound of Theorem~\ref{thm:fine} for uniform points, $\tfrac12N/n$, and the solid line its leading-order value $\tfrac18N/n$; for the block-constant instances both are higher by the factor $J/A=1.34$.}
\label{fig:scaling}
\end{figure}

\begin{remark}\label{rem:loose}
In the third row of Table~\ref{tab:num} $f_{\min}$ is about $10^{-4}$ of the maximum, so the condition $\Lambda s/f_{\min}\le\tfrac1{10}$ of Proposition~\ref{prop:lip} and Theorem~\ref{thm:lipfine} fails on every grid used there, yet the identity holds to $3\%$. The proofs use the worst cell; a version with $\Lambda$ and $f_{\min}$ taken cell by cell would cover more. We also expect the true dependence on the variation of $f$ within a cell to be of second order, as it is for $\int\sqrt f$, where the proposition has first order; we have no proof.
\end{remark}

\section{Refinements of the identity}\label{app:refine}

The error of Theorem~\ref{thm:id} is smaller when the density is constant on blocks of cells or Lipschitz. No theorem of the main text depends on these statements; they locate the second row of Figure~\ref{fig:phase} and are used to read the simulations of Section~\ref{sec:numerics} and in Sections~\ref{sec:floor} and~\ref{sec:open}.

\begin{theorem}[refined error on a finer grid]\label{thm:fine}
Let $N_0$ divide $N$, so that each of the $N_0$ coarse cells (\emph{blocks}) is a union of $k=N/N_0$ cells. Let $X$ be $n$ independent points from a density $f$ that is constant on each block, with block probabilities $p_b$, and put
\[
J=\int_{\{f>0\}}f^{-1/2}=N_0^{-3/2}\sum_{b:\,p_b>0}p_b^{-1/2},\qquad E_0=6\sqrt{N_0}+R_{N_0}(X)+\sqrt{V/\kappa},
\]
where $R_{N_0}$ is the rate term of Theorem~\ref{thm:id} on the coarse grid. Then with probability at least $1-2\kappa$,
\[
-E_0\ \le\ L(X)-\beta\sqrt n\,A_N(X)\ \le\ E_0+\beta\sqrt{8/\kappa}+\frac{\beta J}{2}\cdot\frac{N}{\sqrt n}.
\]
If moreover $np_b\ge k$ for every block with $p_b>0$, then with the same probability
\[
\Bigl|\,L(X)-\beta\sqrt n\,A_N(X)-\frac{\beta J}{8}\Bigl(1-\frac{N_0}{N}\Bigr)\frac{N}{\sqrt n}\Bigr|\ \le\ E_0+\beta\sqrt{8/\kappa}+2.7\,\beta J_3\,\frac{N^2}{n^{3/2}},\qquad J_3=\int_{\{f>0\}}f^{-3/2}.
\]
\end{theorem}

Here $A_N$ is the coefficient on the fine grid. Compared with Theorem~\ref{thm:id} applied directly on the fine grid, the term of order $\sqrt N$ is replaced by $\sqrt{N_0}+N/\sqrt n=\sqrt{N_0}+\sqrt N\cdot(N/n)^{1/2}$, which is smaller whenever there are many points per cell. In relative terms the price of the fine grid is at most $(J/2A)\,N/n$, so the grid may be taken at any resolution up to $N\approx\delta n$; the remaining error, of order $\sqrt{N_0/n}$ by Lemma~\ref{lem:rate}, is set by the density and not by the grid. For uniform points $N_0=1$, $J=J_3=1$, $R_{N_0}=\rho(n)$, and $L(X)=\beta\sqrt n\,A_N(X)+\tfrac{\beta}{8}(1-1/N)N/\sqrt n+O(1)+\rho(n)+O(N^2/n^{3/2})$, where $\rho(n)\le14$ by Lemma~\ref{lem:rate}.

\begin{remark}[the count term, and why we expect Theorem~\ref{thm:id} to be sharp in order]\label{rem:eighth}
The term $\frac{\beta J}{8}(1-N_0/N)N/\sqrt n$ is the leading term of the mean of $\beta\sqrt n(A_{N_0}-A_N)\ge0$: the square root of a fluctuating count is smaller on average than the square root of its mean. It is a property of the estimate and not of the tour, which does not depend on the grid. Adding it back gives an estimate of $L(X)$ whose grid error is $O(N^2/n^{3/2})$, but this needs $J$, which an estimate of $A$ alone does not supply unless the density is known to be uniform. For counts that vary from cell to cell at the scale of the grid itself, for instance alternate cells empty, the occupied cells are islands whose boundary excesses add, and we expect the $\sqrt N$ of Theorem~\ref{thm:id} to be the true order there; we have no proof.
\end{remark}

\begin{proposition}[Lipschitz densities]\label{prop:lip}
Let $X$ be $n$ independent points from a density $f\ge f_{\min}>0$ that is $\Lambda$-Lipschitz on each cell, and suppose $\varepsilon_0:=\Lambda s/f_{\min}\le\tfrac1{10}$. Then with probability at least $1-\kappa$,
\[
\bigl|L(X)-\beta\sqrt n\,A(X)\bigr|\le6\sqrt N+(1+8\varepsilon_0)\bigl(R(X)+\sqrt{V/\kappa}\bigr)+8\varepsilon_0\,\beta\sqrt n\,A(X).
\]
\end{proposition}

Since $R(X)\le14\sqrt N$ (Lemma~\ref{lem:rate}), the relative error is of order $g/\sqrt n+\Lambda/(f_{\min}g)$, which is $O(n^{-1/4})$ for $g\asymp n^{1/4}$. The proof transports each cell's points to uniform points by a map that changes distances by a factor $1+O(\varepsilon_0)$.

\begin{theorem}[Lipschitz densities on a finer grid]\label{thm:lipfine}
Let $f\ge f_{\min}>0$ be $\Lambda$-Lipschitz on $Q$, let $N_1$ divide $N$, with cells of side $s_1$ on the coarse grid, and suppose $\varepsilon_1:=\Lambda s_1/f_{\min}\le\tfrac1{10}$. Write $p_c$ for the probability of a cell of the fine grid, $J_N=N^{-3/2}\sum_cp_c^{-1/2}\le f_{\min}^{-1/2}$, and
\[
E_1=6\sqrt{N_1}+(1+8\varepsilon_1)\bigl(R_{N_1}(X)+\sqrt{V/\kappa}\bigr)+8\varepsilon_1\,\beta\sqrt n\,A_{N_1}(X).
\]
Then with probability at least $1-2\kappa$,
\[
-E_1\ \le\ L(X)-\beta\sqrt n\,A_N(X)\ \le\ E_1+\beta\sqrt{8/\kappa}+\frac{\beta J_N}{2}\cdot\frac{N}{\sqrt n}+\frac{\beta\Lambda^2}{4f_{\min}^{3/2}}\cdot\frac{\sqrt n}{N_1}.
\]
\end{theorem}

The coarse grid $N_1$ is a device of the proof and may be any divisor of $N$; the coefficient is on the grid $N$. With $g_1=\sqrt{N_1}\asymp n^{1/4}$ the relative error is $O(n^{-1/4})+O(N/n)$, so as in Theorem~\ref{thm:fine} the grid may be as fine as $N\approx\delta n$. The last term is of second order in the variation of $f$ across a coarse cell.

\section{Proofs}\label{app:proofs}

The proofs follow the order of the statements, with those of Appendix~\ref{app:refine} last.

\subsection{The identity}

\begin{lemma}[partition, deterministic]\label{lem:part}
For every finite $X\subset Q$ in general position,
\[
-\bigl(2\sqrt{N}+4.5\bigr)\ \le\ \sum_cL(X\cap c)-L(X)\ \le\ 6\sqrt N ,
\]
and the left side may be replaced by $0$ when $N=1$. In particular the difference is at most $6\sqrt N$ in absolute value. Also, any $m$ points of $Q$ have a tour of length at most $2\sqrt m+4.5$.
\end{lemma}

\begin{proof}
\emph{Left inequality.} Choose one point in each occupied cell and let $\Gamma$ be the set chosen, $|\Gamma|\le N$. The union of the cell tours and an optimal tour of $\Gamma$ is a connected multigraph with all degrees even, so it has an Eulerian circuit, and shortcutting it gives a tour of $X$. Hence $L(X)\le\sum_cL(X\cap c)+L(\Gamma)$. For the last claim of the lemma, which gives $L(\Gamma)\le2\sqrt N+4.5$, cut $Q$ into $k=\lceil\sqrt m\rceil$ horizontal strips of height $1/k$ and visit the points strip by strip, left to right in odd strips and right to left in even ones. The horizontal travel is at most $k$ in total, since the path that also runs to both walls in every strip travels one unit per strip and no less than ours. The vertical travel is at most $1/k$ per point and $2/k$ per strip crossed (a change that skips $j$ empty strips costs at most $(j+2)/k$), and closing the path costs at most $\sqrt2$; the total is at most $k+m/k+2+\sqrt2\le2\sqrt m+4.5$. For $N\ge4$ this is at most $6\sqrt N$.

\emph{Right inequality.} This is Theorem~3 of Karp \cite{Karp77}: for a rectangle $Y$, an optimal tour of the cities in $Y$ exceeds the part of the optimal tour of all cities inside $Y$ by at most $\tfrac32$ times the perimeter of $Y$, which for a cell is our $6s$. Alexander \cite{Alexander94} traces the patching to Lemma~2 of \cite{BHH}. We give the argument. Let $T$ be an optimal tour of $X$ and $c$ a cell with $|X\cap c|\ge2$ that $T$ leaves. The part of $T$ inside $c$ that carries points of $X$ is a union of $k\ge1$ paths with their $2k$ endpoints on $\partial c$. These endpoints cut $\partial c$ into $2k$ arcs; the arcs taken alternately form two perfect matchings of the endpoints whose lengths add to $4s$, so one has length at most $2s$. Add it, and add all of $\partial c$ once. Every degree is now even and the multigraph is connected through $\partial c$, so shortcutting an Eulerian circuit gives a tour of $X\cap c$ of length at most $|T\cap c|+6s$. Summing over at most $N$ cells, $\sum_cL(X\cap c)\le L(X)+6sN$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:rate}]
Let $\Pi_\lambda$ be a Poisson process of intensity $\lambda$ on $Q$ and $\psi(\lambda)=\E L(\Pi_\lambda)$. Since $\E L_m/\sqrt m\to\beta$, the number $Z_\lambda$ of points of $\Pi_\lambda$ satisfies $Z_\lambda/\lambda\to1$ in mean square, and $L(\Pi_\lambda)/\sqrt\lambda\le2\sqrt{Z_\lambda/\lambda}+4.5/\sqrt\lambda$ is uniformly integrable, $\psi(\lambda)/\sqrt\lambda\to\beta$.

\emph{Poisson points.} Fix $\lambda>0$ and a grid of $N=g^2$ cells, and consider $\Pi_{g^2\lambda}$. Its cell counts are independent Poisson variables of mean $\lambda$, and given the counts the points of a cell are uniform in it, so $\E L(\Pi_{g^2\lambda}\cap c)=\psi(\lambda)/g$ for each cell. Taking expectations in Lemma~\ref{lem:part},
\[
g\,\psi(\lambda)-6g\ \le\ \psi(g^2\lambda)\ \le\ g\,\psi(\lambda)+2g+4.5 .
\]
Divide by $g\sqrt\lambda$ and let $g\to\infty$: $\ \psi(\lambda)-6\le\beta\sqrt\lambda\le\psi(\lambda)+2$.

\emph{One more point.} Deleting a point from a tour and joining its neighbours does not lengthen it, so $\E L_j\le\E L_{j+1}$. Inserting a new point next to its nearest neighbour among $j\ge1$ points lengthens a tour by at most twice the distance $D$ between them. For $x\in Q$ and $r\le\sqrt2$ the image of $Q$ under the homothety of centre $x$ and ratio $r/\sqrt2$ lies in $Q$, by convexity, and within distance $r$ of $x$, and has area $r^2/2$; so $\Pr(D>r)\le(1-r^2/2)^j\le e^{-jr^2/2}$ and $\E D\le\int_0^\infty e^{-jr^2/2}\,dr=\sqrt{\pi/(2j)}$. Hence $0\le\E L_{j+1}-\E L_j\le c_1/\sqrt j$ with $c_1=\sqrt{2\pi}$, for $j\ge1$, and $L_1=L_0=0$.

\emph{Fixed number of points.} Let $n\ge2$ and let $Z$ be Poisson of mean $n$, so that $\psi(n)=\E[\E L_Z]$. If $Z>n$ then $\E L_Z-\E L_n\le c_1(Z-n)/\sqrt n$. If $Z<n$ then, with $a_0=\max\{Z,1\}$ and $j^{-1/2}\le2(\sqrt j-\sqrt{j-1})$,
\[
\E L_n-\E L_Z\le c_1\sum_{j=a_0}^{n-1}j^{-1/2}\le2c_1\bigl(\sqrt{n-1}-\sqrt{a_0-1}\bigr)\le\frac{2c_1\,(n-Z)}{\sqrt{n-1}}\le\frac{2\sqrt2\,c_1\,(n-Z)}{\sqrt n}.
\]
Since $\E|Z-n|\le\sqrt n$, $\ |\E L_n-\psi(n)|\le2\sqrt2\,c_1\le7.1$. With the bounds for Poisson points, $-9.1\le\E L_n-\beta\sqrt n\le13.1$. For $n\le1$ the tour length is $0$ and $\beta\le2$, by the bound $L_m\le2\sqrt m+4.5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:id}]
Given the counts, $L(X\cap c)$ has the law of $s\,L_{n_c}$, so $\bigl|\E[L(X\cap c)\mid(n_c)]-s\beta\sqrt{n_c}\bigr|=s\rho(n_c)$ and
\[
\Bigl|\sum_c\E\bigl[L(X\cap c)\mid(n_c)\bigr]-\frac{\beta}{\sqrt N}\sum_c\sqrt{n_c}\Bigr|\le R(X),\qquad \frac{\beta}{\sqrt N}\sum_c\sqrt{n_c}=\beta\sqrt n\,A(X).
\]
The cells are independent given the counts, so the conditional variance of $\sum_cL(X\cap c)$ is at most $Ns^2V=V$, and Chebyshev's inequality bounds its deviation by $\sqrt{V/\kappa}$ with probability $1-\kappa$. Lemma~\ref{lem:part} adds at most $6\sqrt N$.

For the bound on $R$, fix $\varepsilon>0$ and choose $m_\varepsilon$ with $\rho(m)\le\varepsilon\sqrt m$ for $m\ge m_\varepsilon$. For $m<m_\varepsilon$, $\rho(m)\le\E L_m+\beta\sqrt m\le(2+\beta)\sqrt{m_\varepsilon}+4.5=:C_\varepsilon$. Hence $R(X)\le\varepsilon s\sum_c\sqrt{n_c}+sNC_\varepsilon=\varepsilon\sqrt n\,A(X)+C_\varepsilon\sqrt N$.
\end{proof}

\subsection{Counting queries}

\begin{proof}[Proof of Theorem~\ref{prop:range}]
For a uniformly random cell $c$, $\E\sqrt{n_c}=\frac1N\sum_c\sqrt{n_c}=A\sqrt{n/N}$ and $\E n_c=n/N$. Hence $\E\check A=A$ and $\Var(\check A)=\frac Nn\cdot\frac1t\bigl(\frac nN-A^2\frac nN\bigr)=(1-q)/t$. Chebyshev's inequality gives the last claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rangelow}]
A vector of $\mathcal X_j$ has $\sum_c\sqrt{n_c}=2\sqrt h\,(N'-j)+\sqrt{2h}\,j=2\sqrt h\,N'\bigl(1-j\kappa_0/(2N')\bigr)$ and $\sqrt{nN}=2\sqrt{hN'M}$, which gives $A$; write $A_j$ for it.

Give the procedure more: let it ask for the type of a pair, empty, $F=(h,h)$ or $S=(0,2h)$, which determines the counts of both cells. Choose the $N'$ occupied pairs uniformly at random and give each of them type $S$ independently with probability $p_0=2\eta$ (hypothesis $H_0$) or $p_1=2\eta+d$, $d=8\delta/\kappa_0$ ($H_1$). Every outcome is a vector of $\mathcal X$, because a pair holds $2h$ points whatever its type. The number $J$ of pairs of type $S$ is binomial with standard deviation at most $\sqrt{N'}/2$, so by Chebyshev's inequality, with probability at least $\frac{15}{16}$, $|J-p_bN'|\le2\sqrt{N'}$ under $H_b$, for $b=0$ and for $b=1$. For such values $j_0$ and $j_1$, since $\sqrt{N'}\ge\kappa_0/\delta$,
\[
j_1-j_0\ \ge\ \frac{8\delta N'}{\kappa_0}-4\sqrt{N'}\ \ge\ \frac{4\delta N'}{\kappa_0},\qquad A_{j_0}-A_{j_1}=\frac{\sqrt\omega\,\kappa_0\,(j_1-j_0)}{2N'}\ge2\delta\sqrt\omega>\delta\,(A_{j_0}+A_{j_1}),
\]
so the intervals $[(1-\delta)A,(1+\delta)A]$ for the two values are disjoint. Hence thresholding the output of the procedure tells $H_0$ from $H_1$ with error at most $\frac13+\frac1{16}$ under each, and the total variation distance between the transcripts under the two hypotheses is at least $1-2\bigl(\frac13+\frac1{16}\bigr)=\frac5{24}$.

Now bound that distance. We may assume the pairs asked are distinct. Which pairs are occupied has the same law under both hypotheses, and given the past the unasked pairs are exchangeable, so the answer to a query differs in law between the hypotheses only through the type of the pair when it is occupied, which is $S$ with probability $p_b$ independently of the past. By the chain rule the Kullback--Leibler divergence between the transcripts is the expected number of occupied pairs asked, times the divergence between the two Bernoulli laws. The first is at most $t\omega$ whatever the strategy, because the fraction of occupied pairs among those not yet asked is a martingale with mean $\omega$, and the second is at most
\[
\chi^2=d^2\Bigl(\frac1{p_1}+\frac1{1-p_1}\Bigr)\le d^2\Bigl(\frac1{2\eta}+4\Bigr)\le\frac{3d^2}{2\eta}=\frac{96\,\delta^2}{\eta\,\kappa_0^2},
\]
since $p_1\ge2\eta$, $p_1\le\frac12+\frac14$ by $\delta\le\kappa_0/32$, and $4\le1/\eta$. By Pinsker's inequality $\frac5{24}\le\sqrt{t\omega\chi^2/2}$, that is $t\ge0.0868/(\omega\chi^2)\ge\eta\kappa_0^2/(1110\,\delta^2\omega)$. For the translation after the theorem, $\kappa_0(1-\kappa_0/4)=\frac12$ and $\eta\kappa_0=1-\sqrt{q_0}\ge(1-q_0)/2$ when $\omega=1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rect}]
One query gives $n$. Draw $r$ uniformly from $\{1,\dots,n\}$. A binary search over the rectangles formed by the first $j$ columns finds, with $\lceil\log_2g\rceil$ queries, the column that holds the $r$-th point in column order, and leaves the counts of the two bracketing rectangles known; a second binary search over the first $i$ cells of that column finds the cell with $\lceil\log_2g\rceil$ more, and the two bracketing counts give $n_c$. That is at most $\log_2N+2$ queries per draw, and $\log_2N+3$ with the query for $n$. The cell found is $c$ with probability $n_c/n$. Then $\E\,n_c^{-1/2}=\sum_c(n_c/n)\,n_c^{-1/2}=A\sqrt{N/n}$ and $\E\,n_c^{-1}=\phi_XN/n$, so $\E\breve A=A$ and $\Var(\breve A)=(\phi_X-q)/t$. Chebyshev's inequality gives the last claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rectlow}]
The formula for $A$ follows from $\sum_c\sqrt{n_c}=4\sqrt h\,(B-j)+2\sqrt{2h}\,j$ and $\sqrt{nN}=4B\sqrt h$, which is the formula of Theorem~\ref{thm:rangelow} with $N'=M=B$ and $\omega=1$.

(a) A rectangle of cells meets a block in the whole block, in one of its rows or columns, in a single cell, or not at all. In the first three cases the number of points in the intersection is $4h$, $2h$ and $2h$ whatever the type of the block. It meets a block in a single cell only if one of its four corner points is the centre of the block. So the answer to a query is determined by the types of at most four blocks, where the type records which diagonal is occupied. Give the procedure these types. Let each block be of the second kind independently with probability $p_0=2\eta$ or $p_1=2\eta+8\delta/\kappa_0$, with its diagonal chosen by a fair coin; every outcome is a vector of $\mathcal Y$, and the coins carry no information. In the proof of Theorem~\ref{thm:rangelow}, with $N'=M=B$ and $\omega=1$, one answer now reveals at most four independent block types, so its conditional divergence is at most four times that of one type, and the proof gives $4t\ge\eta\kappa_0^2/(1110\,\delta^2)$.

(b) Put $K=2\eta B$ and $\Delta=\lceil4\delta B/\kappa_0\rceil$; as in the proof of Theorem~\ref{thm:coherent}(b) below the procedure distinguishes $\mathcal Y_K$ from $\mathcal Y_{K+\Delta}$. One application of $O_\square$ can be carried out with a bounded number of queries to the string of block types, to compute the types at the four corners and to erase them. The relation ``in place'' of the proof of Theorem~\ref{thm:coherent}(b), with $N'=B$ and with either diagonal allowed for the blocks that change, which multiplies the number of partners and the number that differ at a position by the same factor, gives $\Omega\bigl(\sqrt{(B-K)(K+\Delta)}/\Delta\bigr)$ queries, and $\sqrt{(B-K)(K+\Delta)}/\Delta\ge\sqrt{BK/2}\,\kappa_0/(5\delta B)=\kappa_0\sqrt\eta/(5\delta)$.

(c) The binary search of Proposition~\ref{prop:rect}, run on a uniform superposition of ranks $r\in\{1,\dots,n\}$, gives $n^{-1/2}\sum_r\ket r\ket{c(r)}\ket{n_{c(r)}}$ with $\log_2N+O(1)$ applications of $O_\square$, the counts met during the search being kept with the rank. This is a unitary of the kind \cite{Hamoudi21} assumes, with the rank and those counts as the unmeasured part, for the random variable $n_c^{-1/2}$ with $c$ drawn with probability $n_c/n$; its mean is $A\sqrt{N/n}$ and its second moment is $\phi_XN/n$, so the ratio of its standard deviation to its mean is $\sqrt{(\phi_X-q)/q}$. The comparison and rotation oracles act on the register that holds $n_c$ and need no further query.
\end{proof}

\subsection{Cell labels}

\begin{lemma}[square roots of counts]\label{lem:sqrt}
Let $(n_c)$ be the counts of $n$ independent labels with probabilities $(p_c)$ on a set of $M$ cells. Then $\Var\bigl(\sum_c\sqrt{n_c}\bigr)\le2M$, and for every cell with $\mu_c=np_c>0$,
\[
\sqrt{\mu_c}-\frac{1}{2\sqrt{\mu_c}}\ \le\ \E\sqrt{n_c}\ \le\ \sqrt{\mu_c},
\qquad
\Bigl|\E\sqrt{n_c}-\sqrt{\mu_c}+\frac{1-p_c}{8\sqrt{\mu_c}}\Bigr|\le\Bigl(1+\frac{5}{16\mu_c}\Bigr)\mu_c^{-3/2}.
\]
\end{lemma}

\begin{proof}
The upper bound is Jensen's inequality. For the lower bound, $\sqrt y\ge\sqrt\mu+\frac{y-\mu}{2\sqrt\mu}-\frac{(y-\mu)^2}{2\mu^{3/2}}$ for $y\ge0$: with $t=\sqrt{y/\mu}$ this reads $(t-1)^2\le(t-1)^2(t+1)^2$. Take expectations and use $\Var(n_c)\le\mu_c$.

For the last claim put $u=n_c/\mu_c-1\ge-1$ and $h(u)=\sqrt{1+u}-\bigl(1+\tfrac u2-\tfrac{u^2}8+\tfrac{u^3}{16}\bigr)$. By Taylor's formula with integral remainder, $h(u)/u^4=-\tfrac{5}{32}\int_0^1(1+uv)^{-7/2}(1-v)^3\,dv$, which is negative and decreasing in $|u|$ for $u<0$, with value $-\tfrac5{16}$ at $u=-1$, and at least $-\tfrac5{128}$ for $u\ge0$. So $-\tfrac5{16}u^4\le h(u)\le0$. For a binomial count, $\E u=0$, $\E u^2=(1-p_c)/\mu_c$, $|\E u^3|\le\mu_c^{-2}$ and $\E u^4\le3\mu_c^{-2}+\mu_c^{-3}$. Taking expectations of $\sqrt{n_c}=\sqrt{\mu_c}\,\bigl(1+\tfrac u2-\tfrac{u^2}8+\tfrac{u^3}{16}+h(u)\bigr)$ gives the claim, since $\tfrac1{16}+\tfrac5{16}\cdot3=1$.

For the variance use the Efron--Stein inequality. Resampling the label of point $i$ from cell $a$ to cell $a'$ changes $Z=\sum_c\sqrt{n_c}$ by $d_{\rm out}-d_{\rm in}$, where $d_{\rm out}=\sqrt{n_a}-\sqrt{n_a-1}\le n_a^{-1/2}$ and $d_{\rm in}=\sqrt{j+1}-\sqrt j\le(j+1)^{-1/2}$, $j$ being the count of $a'$ among the other $n-1$ points. Now $\sum_id_{\rm out}^2\le\sum_i1/n_{a(i)}\le M$, and $\E d_{\rm in}^2\le\sum_cp_c\,\E\frac{1}{\mathrm{Bin}(n-1,p_c)+1}\le\sum_cp_c\cdot\frac{1}{np_c}=M/n$. Hence $\Var(Z)\le\frac12\sum_i\E(d_{\rm out}-d_{\rm in})^2\le\sum_i\E(d_{\rm out}^2+d_{\rm in}^2)\le2M$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:classical}]
(a) Write $p_c=n_c/n$ and $\hat p_c=t_c/t$. By Jensen's inequality $\E\sqrt{\hat p_c}\le\sqrt{p_c}$, and $\sqrt{p_c}-\E\sqrt{\hat p_c}\le\E|\hat p_c-p_c|/\sqrt{p_c}\le1/\sqrt t$. Summing over the $N$ cells, $0\le A-\E\tilde A\le\sqrt{N/t}$. Changing one label changes two of the $\hat p_c$ by $1/t$, hence $\tilde A$ by at most $2/\sqrt{tN}$, and McDiarmid's inequality gives $\Pr(|\tilde A-\E\tilde A|>x)\le2\exp(-x^2N/2)$.

(b) For a distribution $p$ on the $N$ cells let $A(p)=\sum_c\sqrt{p_c/N}$. Theorem~2 of \cite{VV11} states: for every constant $\tau<\tfrac14$ there are distributions $p^+$ and $p^-$ such that $p^+$ is within $C\tau|\log\tau|$ of the uniform distribution on $N$ elements and $p^-$ within $C\tau|\log\tau|$ of the uniform distribution on $N/2$ elements, in relative earthmover distance, and which are indistinguishable to testers that use $k=\frac{\tau}{32}N/\log N$ samples. The proof is outlined there and given in the full version \cite{VV10}, from which we take two further facts: every element of the supports, which have at most $N$ elements, has probability at least $1/N$, and the fingerprints of a Poisson($k$) number of samples from $p^+$ and from $p^-$ have total variation distance tending to zero as $k\to\infty$ for fixed $\tau$ (the remarks after Definitions~12 and~17 there, and Proposition~21). A procedure that uses $t\le k/2$ samples can be run on a Poisson($k$) number of them except with probability $e^{-k/8}$, so the same holds for $t=\frac{\tau}{64}N/\log N$ samples. The fingerprint of a sample records how many elements were seen once, twice, and so on. Independent samples are exchangeable, so given the fingerprint the pattern of coincidences among them has the same law under any distribution; hence closeness of fingerprints is the same as closeness of the samples after a uniformly random relabelling of the $N$ elements. We therefore take as hard instances $p^+\circ\pi$ and $p^-\circ\pi$ with $\pi$ a uniformly random permutation of the cells. The coefficient $A$ does not depend on $\pi$, a procedure correct on every histogram state is correct on these mixtures, and the steps below apply for each fixed $\pi$. The relative earthmover distance $\mathcal R$ is the least cost of transporting the probability mass of one distribution onto the other when moving a unit of mass from an element of probability $x$ to one of probability $y$ costs $|\log(x/y)|$.

\emph{$A$ is Lipschitz.} A unit of mass at an element of probability $x$ contributes $(Nx)^{-1/2}$ to $A$. For $x,y\ge1/N$, $\bigl|(Nx)^{-1/2}-(Ny)^{-1/2}\bigr|\le\tfrac12|\log(x/y)|$, because the derivative of $(Nx)^{-1/2}$ with respect to $\log x$ is $-\tfrac12(Nx)^{-1/2}$, at most $\tfrac12$ in absolute value there. Hence $|A(p)-A(p')|\le\tfrac12\mathcal R(p,p')$ for distributions whose supports have probabilities at least $1/N$. (With a floor of $c/N$ in place of $1/N$ the constant $\tfrac12$ becomes $1/(2\sqrt c)$ and the argument is unchanged with a smaller $\tau$.) The uniform distributions on $N$ and on $N/2$ cells have $A=1$ and $A=1/\sqrt2$, so
\[
A(p^+)\ge1-\tfrac12C\tau|\log\tau|,\qquad A(p^-)\le\tfrac1{\sqrt2}+\tfrac12C\tau|\log\tau| .
\]
Given $\delta_0<\tfrac12(1-\tfrac1{\sqrt2})$, choose $\tau$ so small that these differ by more than $2\delta_0+2N^{-1/4}$ for large $N$, and put $c_0=\tau/64$.

\emph{Rounding to histogram states.} Round the probabilities on the support of $p^\pm$ to multiples of $1/n$, changing each by at most $1/n$ and keeping the sum, to obtain count vectors $q^\pm$. Then $|A(p^\pm)-A(q^\pm)|\le\sqrt{N/n}\le N^{-1/4}$, and $\chi^2(q^\pm\|p^\pm)\le N\cdot n^{-2}\cdot N$, so by Pinsker's inequality $t$ samples from $q^\pm$ and from $p^\pm$ are within total variation $\sqrt{t/2}\,N/n\le N^{3/2}/n\le1/\log N$. Hence $t$ labels from the histogram states $q^+$ and $q^-$ are within total variation $o(1)$, while a procedure correct within $\pm\delta_0$ with probability $2/3$ would tell them apart with probability $2/3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:smooth}]
Let $p_c$ be the probability of coarse cell $c$ and $A(p)=\sum_c\sqrt{p_c/N_2}$. Three terms. First, $0\le A(p)-\int\sqrt f\le\Lambda^2/(4f_{\min}^{3/2}N_2)$: on a cell of side $s'$ the mean of $\sqrt f$ is at most $\sqrt{\bar f_c}$ by Jensen, and at least $\sqrt{\bar f_c}-\mathrm{var}_c(f)/(2\bar f_c^{3/2})$ by the inequality used in Lemma~\ref{lem:sqrt}, with $\mathrm{var}_c(f)\le\Lambda^2s'^2/2$; sum over cells. Second, by Lemma~\ref{lem:sqrt}, $0\le\sqrt{tp_c}-\E\sqrt{t_c}\le1/(2\sqrt{tp_c})$, so $0\le A(p)-\E\tilde A'\le\frac{1}{2t\sqrt{N_2}}\sum_cp_c^{-1/2}\le N_2/(2\sqrt{f_{\min}}\,t)$, since $p_c\ge f_{\min}/N_2$. Third, by Lemma~\ref{lem:sqrt}, $\Var(\tilde A')\le2N_2/(tN_2)=2/t$.
\end{proof}

\subsection{Quantum states and queries in superposition}

\begin{proof}[Proof of Theorem~\ref{thm:up}]
Each copy is accepted with probability $|\braket{u}{\nu_X}|^2=q$, so $t\hat q$ is binomial and $\Pr(|\hat q-q|>\delta q)\le(1-q)/(tq\delta^2)$ by Chebyshev. Finally $|\hat A-A|=|\hat q-q|/(\hat A+A)\le|\hat q-q|/A$, so $|\hat A-A|/A\le|\hat q-q|/q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:low}]
Put $\delta_1=\tfrac32\delta$, so that $\sqrt{N/n}\le\tfrac49\delta_1A_0$, $\delta_1\le\varphi_0\tan\varphi_0/12$, $\delta_1\le\tan\varphi_0/10$ and $\delta_1\le\tfrac38$.
Let $w=(u-A_0\nu_0)/\sin\varphi_0$, a unit vector orthogonal to $\nu_0$, and $v_\theta=\cos\theta\,\nu_0+\sin\theta\,w$. Then $\braket{u}{v_\theta}=\cos(\varphi_0-\theta)$, and $v_\theta=\frac{\sin(\varphi_0-\theta)}{\sin\varphi_0}\nu_0+\frac{\sin\theta}{\sin\varphi_0}u$ has non-negative entries for $0\le\theta\le\varphi_0$. For $\theta\le\varphi_0/2$ the derivative $\sin(\varphi_0-\theta)$ of $\cos(\varphi_0-\theta)$ lies between $\tfrac12\sin\varphi_0$ and $\sin\varphi_0$. Since $\delta_1\le\varphi_0\tan\varphi_0/12$, there is $\theta\le\varphi_0/2$ with $\cos(\varphi_0-\theta)=(1+3\delta_1)A_0$, and it satisfies $\theta\le6\delta_1\cot\varphi_0$.

Round the numbers $nv_{\theta,c}^2$ to integers $m_c\ge0$ with $\sum_cm_c=n$ and $|m_c-nv_{\theta,c}^2|<1$, and let $\nu_1=(\sqrt{m_c/n})_c$. Since $(\sqrt a-\sqrt b)^2\le|a-b|$, $\|\nu_1-v_\theta\|\le r:=\sqrt{N/n}$. Therefore $A_1=\braket{u}{\nu_1}\ge(1+3\delta_1)A_0-r\ge(1+2\delta_1)A_0$, and the angle between $\nu_0$ and $\nu_1$ is at most $\theta+1.05r\le6\delta_1\cot\varphi_0+0.47\delta_1\cos\varphi_0\le6.5\,\delta_1\cot\varphi_0$. Hence
\[
F:=|\braket{\nu_0}{\nu_1}|^2\ \ge\ 1-x,\qquad x=42.3\,\delta_1^2\cot^2\varphi_0=42.3\,\delta_1^2\,\frac{q_0}{1-q_0}\le\tfrac12 ,
\]
the last by $\delta_1\le\tan\varphi_0/10$.

An estimate within relative error $\delta=\tfrac23\delta_1$ separates $A_0$ from $A_1$, because $(1+2\delta_1)(1-\tfrac23\delta_1)>1+\tfrac23\delta_1$ for $\delta_1<\tfrac12$. So the measurement distinguishes $\nu_0^{\otimes t}$ from $\nu_1^{\otimes t}$ with error at most $1/3$. For two pure states the least error is $\tfrac12\bigl(1-\sqrt{1-F^t}\bigr)$ \cite{Helstrom}, so $F^t\le8/9$ and
\[
t\ \ge\ \frac{\ln(9/8)}{\ln(1/F)}\ \ge\ \frac{0.1177}{2\ln2\cdot x}\ \ge\ \frac{1-q_0}{498\,q_0\,\delta_1^2}=\frac{1-q_0}{1121\,q_0\,\delta^2},
\]
using $\ln\frac1{1-x}\le2x\ln2$ on $[0,\tfrac12]$. This is stronger than the stated bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:coherent}(b)]
Put $K=2\eta N'$ and $\Delta=\lceil4\delta N'/\kappa_0\rceil$. Since $\delta N'\ge\kappa_0$ and $\delta\le\kappa_0/32$, $\Delta\le5\delta N'/\kappa_0\le N'/4$, and $K\le N'/2$. As $A_K-A_{K+\Delta}\ge2\delta\sqrt\omega>2\delta A_K$, the procedure distinguishes $\mathcal X_K$ from $\mathcal X_{K+\Delta}$. Describe a vector by the string of its pair types in $\{E,F,S\}^M$. One application of $O$ can be carried out with a bounded number of queries to this string, to compute the type of the pair and to erase it again, so it is enough to bound the number of queries to the string. Theorem~6 of \cite{Ambainis02} states: if $\mathcal P\subset\mathcal S\times\mathcal T$ is a relation between two sets of strings over a finite alphabet that the algorithm must tell apart, every $x\in\mathcal S$ has at least $\mu$ partners and every $y\in\mathcal T$ at least $\mu'$, and $l_{\max}$ is the maximum over $(x,y)\in\mathcal P$ and positions $i$ with $x_i\ne y_i$ of the product of the number of partners of $x$ that differ from it at $i$ and the number of partners of $y$ that differ from it at $i$, then $\Omega(\sqrt{\mu\mu'/l_{\max}})$ queries are needed. Take $\mathcal S=\mathcal X_K$, $\mathcal T=\mathcal X_{K+\Delta}$ and let $z=M-N'$ be the number of empty pairs.

\emph{In place.} Relate $x$ to $y$ when $y$ is $x$ with $\Delta$ pairs of type $F$ changed to $S$. Then $\mu=\binom{N'-K}\Delta$, $\mu'=\binom{K+\Delta}\Delta$, the two numbers at a differing position are $\mu\Delta/(N'-K)$ and $\mu'\Delta/(K+\Delta)$, and the bound is $\Omega\bigl(\sqrt{(N'-K)(K+\Delta)}/\Delta\bigr)$.

\emph{Moving.} If $z\ge\Delta$, relate $x$ to $y$ when $y$ is $x$ with $\Delta$ pairs of type $F$ emptied and $\Delta$ empty pairs given type $S$. Then $\mu=\binom{N'-K}\Delta\binom z\Delta$ and $\mu'=\binom z\Delta\binom{K+\Delta}\Delta$. At a position where $x$ has $F$ and $y$ is empty the two numbers are $\mu\Delta/(N'-K)$ and $\mu'\Delta/z$; at a position where $x$ is empty and $y$ has $S$ they are $\mu\Delta/z$ and $\mu'\Delta/(K+\Delta)$. So the bound is $\Omega\bigl(\sqrt{z\,\min\{N'-K,K+\Delta\}}/\Delta\bigr)$.

Since $K\le N'/2$ and $\Delta\le N'/4$, both $N'-K$ and $K+\Delta$ are at least $K$, and $N'-K\ge N'/2$. If $\omega>2/3$ the first bound is at least of order $\sqrt{N'K}/\Delta\ge\sqrt{\omega MK}/\Delta$. If $\omega\le2/3$ then $z\ge M/3\ge N'/2\ge\Delta$ and the second is at least $\sqrt{MK/3}/\Delta$. In both cases the number of queries is $\Omega(\sqrt{MK}/\Delta)$, and $\sqrt{MK}/\Delta\ge\sqrt{2\eta N'M}\,\kappa_0/(5\delta N')=(\kappa_0/5\delta)\sqrt{2\eta/\omega}$. We checked the four counts of partners by enumeration for $M=6$, $N'=4$, $K=\Delta=1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:length}]
Fix a count vector in $\mathcal C$. By Theorem~\ref{thm:id} with $\kappa=\frac1{12}$ and Lemma~\ref{lem:rate}, with probability at least $\frac{11}{12}$ over the points, $|L-\beta\sqrt n\,A|\le E:=20\sqrt N+\sqrt{12V}$. On that event and the event that the procedure succeeds,
\[
|\hat L-\beta\sqrt n\,A|\le\tfrac\delta3L+E\le\tfrac\delta3\,\beta\sqrt n\,A+2E\le\delta\,\beta\sqrt n\,A ,
\]
because $E\le\frac\delta3\beta\sqrt n\,A$ by the condition on $n$. Both events hold with probability at least $\frac34-\frac1{12}=\frac23$. The output $\hat L/(\beta\sqrt n)$ is again conditionally independent of the points given the counts, so it is a procedure of the kind the lower bounds address.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:basis}]
A computational-basis measurement of a copy returns a cell with probability $n_c/n$. We may take $t\le N/2$, since otherwise there is nothing to prove. In $t$ draws a repeated cell occurs with probability at most $t^2/(2N)$ in the first case and at most $t^2/N$ in the second. Conditioned on no repeat, the outcome is a uniformly random sequence of $t$ distinct cells in both cases, in the second because $S$ is uniformly random. The two outcome distributions are therefore within total variation $1.5\,t^2/N$, and error at most $1/3$ needs total variation at least $1/3$, i.e.\ $t\ge\sqrt{2N}/3$. For the last sentence, both copies are accepted with probability $1$ in the first case and $1/4$ in the second.
\end{proof}

\subsection{Windows of points}

\begin{proof}[Proof of Proposition~\ref{prop:window}]
Both edges at $X_i$ in the tour of a window end at $X_i$ and join it to points within distance $r/\sqrt n$, so $0\le f_r(i)\le r/\sqrt n$, with $f_r(i)=0$ when the window holds no other point, and the standard deviation $\sigma$ of $f_r(i)$ over a uniform index is at most $r/\sqrt n$. (a) For a sample of $t$ distinct indices the mean of $f_r$ over the sample has variance $\frac{\sigma^2}t\cdot\frac{n-t}{n-1}$; multiply by $n^2$ and use $n/(n-1)\le2$. (b) Theorem~4.2 of \cite{Hamoudi21} gives the mean of a random variable with standard deviation $\sigma$ to within $\sigma\log(1/\kappa)/T$ with probability at least $1-\kappa$ from $\tilde O(T)$ experiments, when $T\ge\log(1/\kappa)$. An experiment here is one window query at a uniform superposition of indices or its inverse, the functions of the window that the estimator needs being computed without further queries. Take $T=r\sqrt n\log(1/\kappa)/\varepsilon$, which is at least $\log(1/\kappa)$; the error of $n$ times the estimate is then at most $n\sigma\log(1/\kappa)/T\le\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:snake}]
\emph{The family.} Let $C=3R-5$ and $a=1/(3R-2)$, and work on the lattice of step $a$. Take $R$ rows of $C$ lattice points, three steps apart; join consecutive rows by two lattice points, alternately at their right and left ends; and, $R$ being even so that the last row ends on the same side as the first begins, close the curve by a column of lattice points three steps to the left of the rows, joined to the first and last rows by two points each. This is a closed curve through $RC+5R=n$ lattice points with consecutive points one step apart, which with the second positions below fits in the unit square, being $3R-3$ steps wide and $3R-3+\frac14$ steps high. Counting positions along a row from $0$, a point of a row is \emph{movable} if its position is odd and at least three points of the row lie on each side of it; there are $n'=R(3R-10)/2\ge0.43\,n$ of them, and the two curve neighbours of a movable point are fixed. The second position of a movable point is $d=a/4$ above its first. Since $a\sqrt n=\sqrt3R/(3R-2)\in[0.577,0.6]$, $c=2(\sqrt{a^2+d^2}-a)=0.06155\,a$ lies in the stated range.

\emph{The tour.} In every set of the family a point is at distance $a$ or $\sqrt{a^2+d^2}<1.04a<0.62/\sqrt n$ from each of its two curve neighbours. Every other point is at distance at least $\sqrt2\,a$ from it: two points of the lattice that are not consecutive on the curve are at least $\sqrt2a$ apart, with equality only at the corners, where no point is movable; a movable point is two steps or more from the other points of its row and at least $3a-d$ from the other rows. So the curve neighbours of each point are its two nearest points. The length of any tour is the sum over the points of half the lengths of the two tour edges at the point, which is at least the sum of half the two smallest distances from the point; the tour along the curve attains this, so it is optimal, and its length is $na+cK$. It is the only optimal tour, since equality forces the two tour edges at each point to go to its two nearest points and the third nearest is strictly farther.

\emph{(a)} The answer to a query at index $i$ is a function of the positions of the movable points whose first position is within $r/\sqrt n+d\le(1.733\,r+0.25)a$ of the first position of $X_i$, because $1/(a\sqrt n)\le\sqrt3$ and a point moves by at most $d$. Movable points are at least $2a$ apart, so the discs of radius $a$ about their first positions are disjoint, and there are at most $(1.733\,r+1.25)^2\le9r^2\le20r^2$ such points. This set depends on $i$ alone. Put each movable point in its second position independently with probability $p_0=\frac12$ or $p_1=\frac12+\rho$, where $\rho=4/\sqrt{n'}+3\varepsilon/(cn')\le8.07/\sqrt n\le\frac14$. With probability at least $\frac{15}{16}$, $|K-p_bn'|\le2\sqrt{n'}$ under $H_b$, and the values of $L$ under the two hypotheses then differ by at least $c(\rho n'-4\sqrt{n'})=3\varepsilon$, so the procedure tells them apart with error at most $\frac13+\frac1{16}$, as in the proof of Theorem~\ref{thm:rangelow}. The positions are independent, an answer reveals at most $20r^2$ of them, and the divergence between the two laws of one position is at most $\rho^2/(p_1(1-p_1))\le\frac{16}3\rho^2$; so $\frac5{24}\le\sqrt{20r^2\,t\cdot\frac{16}3\rho^2/2}$, which gives $t\ge n/(81000\,r^2)$.

\emph{(b)} Let $K_0=\lfloor n'/2\rfloor$ and $\Delta=\lfloor2\varepsilon/c\rfloor+1\le58\,\varepsilon\sqrt n$. As $\varepsilon\le\sqrt n/300$, $\Delta\le0.194\,n\le n'/2\le n'-K_0$, so sets with $K_0+\Delta$ points in the second position exist. Sets with $K_0$ and with $K_0+\Delta$ movable points in the second position differ in $L$ by $c\Delta>2\varepsilon$, so the procedure tells them apart. Since the positions that determine the answer at index $i$ are fixed by $i$, one window query in superposition can be carried out with at most $40r^2$ queries to the string of positions (compute them, form the answer, uncompute), and telling apart binary strings of length $n'$ with $K_0$ and with $K_0+\Delta$ ones takes $\Omega\bigl(\sqrt{(n'-K_0)(K_0+\Delta)}/\Delta\bigr)=\Omega(n'/\Delta)$ queries, by the relation that changes $\Delta$ zeros into ones.

\emph{(c)} Let $g(i)$ be half the sum of the distances from $X_i$ to its two nearest points. Both lie in the window of radius $1$, so $g(i)$ is computed from one window query, and $L=\sum_ig(i)$. As $a\le g(i)\le1.04a$, the standard deviation of $g$ over a uniform index is at most $0.02a\le0.012/\sqrt n$, and the proof of Proposition~\ref{prop:window}(b) applies with $T=\max\{0.012\sqrt n/\varepsilon,1\}\log(1/\kappa)$.
\end{proof}

\subsection{Refinements of the identity}

\begin{proof}[Proof of Theorem~\ref{thm:fine}]
Write $n_b$ for block counts and $n_c$ for cell counts, and
\[
D:=\beta\sqrt n\,\bigl(A_{N_0}(X)-A_N(X)\bigr)=\frac{\beta}{\sqrt N}\sum_bG_b,\qquad G_b=\sqrt{k\,n_b}-\sum_{c\subset b}\sqrt{n_c}\ \ge0,
\]
the inequality by Cauchy--Schwarz. Since $D\ge0$, Theorem~\ref{thm:id} on the coarse grid gives $L(X)-\beta\sqrt nA_N(X)\ge L(X)-\beta\sqrt nA_{N_0}(X)\ge-E_0$, and it remains to bound $D$ from above.

\emph{Mean.} A cell $c\subset b$ has $\mu_c=np_b/k$, so by Lemma~\ref{lem:sqrt}, $\E\sqrt{n_c}\ge\sqrt{\mu_c}-1/(2\sqrt{\mu_c})$, while $\E\sqrt{k\,n_b}\le\sqrt{k\,np_b}=k\sqrt{\mu_c}$. Hence $\E G_b\le k/(2\sqrt{\mu_c})=k^{3/2}/(2\sqrt{np_b})$, and
\[
\E D\le\frac{\beta}{\sqrt N}\cdot\frac{k^{3/2}}{2\sqrt n}\sum_{b:\,p_b>0}p_b^{-1/2}=\frac{\beta}{\sqrt N}\cdot\frac{k^{3/2}N_0^{3/2}J}{2\sqrt n}=\frac{\beta J}{2}\cdot\frac{N}{\sqrt n}.
\]

\emph{Fluctuation.} By Lemma~\ref{lem:sqrt}, $\Var\bigl(\sum_c\sqrt{n_c}\bigr)\le2N$ and $\Var\bigl(\sum_b\sqrt{k\,n_b}\bigr)\le k\cdot2N_0=2N$, so $\Var(D)\le\frac{\beta^2}{N}\bigl(2\sqrt{2N}\bigr)^2=8\beta^2$ and $|D-\E D|\le\beta\sqrt{8/\kappa}$ with probability $1-\kappa$.

\emph{Leading term.} Assume $np_b\ge k$, so that $\mu_c\ge1$. By the last claim of Lemma~\ref{lem:sqrt}, applied to the $k$ cells of a block (probability $p_b/k$ each) and to the block itself,
\[
\sum_{c\subset b}\E\sqrt{n_c}=k\sqrt{\mu_c}-\frac{k-p_b}{8\sqrt{\mu_c}}\pm1.32\,k\mu_c^{-3/2},\qquad \E\sqrt{k\,n_b}=k\sqrt{\mu_c}-\frac{1-p_b}{8\sqrt{\mu_c}}\pm1.32\,k^{-1}\mu_c^{-3/2},
\]
and $p_b$ cancels in the difference: $\E G_b=\frac{k-1}{8\sqrt{\mu_c}}\pm2.64\,k\mu_c^{-3/2}=\frac{k^{3/2}(1-1/k)}{8\sqrt{np_b}}\pm2.64\,\frac{k^{5/2}}{(np_b)^{3/2}}$. Summing over blocks with $\sum_bp_b^{-1/2}=N_0^{3/2}J$ and $\sum_bp_b^{-3/2}=N_0^{5/2}J_3$,
\[
\E D=\frac{\beta J}{8}\Bigl(1-\frac{N_0}{N}\Bigr)\frac{N}{\sqrt n}\pm2.64\,\beta J_3\,\frac{N^2}{n^{3/2}} .
\]
Combine with $|L(X)-\beta\sqrt nA_{N_0}(X)|\le E_0$ and the fluctuation bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lip}]
Fix a cell $c=[0,s]^2$ after translation, and let $h=f/p_c$ be the density of a point of $X$ given that it lies in $c$. Since $|f-\bar f_c|\le\sqrt2\Lambda s$ on $c$, where $\bar f_c=p_c/s^2\ge f_{\min}$, we have $|s^2h-1|\le\varepsilon:=\sqrt2\,\varepsilon_0\le0.142$, and $h$ is Lipschitz with constant $\Lambda/p_c$. Let $h_1(x_1)=\int_0^sh(x_1,t)\,dt$ and $H(x_1,x_2)=\int_0^{x_2}h(x_1,t)\,dt$, and define the triangular map
\[
S(x_1,x_2)=\Bigl(s\!\int_0^{x_1}\!h_1,\ \ s\,\frac{H(x_1,x_2)}{h_1(x_1)}\Bigr).
\]
$S$ is a bijection of $c$ that carries the density $h$ to the uniform density. It is Lipschitz, and almost everywhere $DS=I+E$ with $E$ lower triangular and
\[
|E_{11}|=|sh_1-1|\le\varepsilon,\qquad |E_{22}|=\Bigl|\frac{sh}{h_1}-1\Bigr|\le\frac{2\varepsilon}{1-\varepsilon},\qquad |E_{21}|\le s\cdot\frac{2s\Lambda/p_c}{h_1}\le\frac{2\varepsilon_0}{1-\varepsilon},
\]
the last because $|\partial_1H|$ and $|h_1'|$ are at most $s\Lambda/p_c$, $H\le h_1$ and $h_1\ge(1-\varepsilon)/s$. Hence $\|E\|\le\bigl(1.42^2+3.30^2+2.33^2\bigr)^{1/2}\varepsilon_0\le4.3\,\varepsilon_0$. Since $c$ is convex, $S$ expands distances by at most $1+4.3\varepsilon_0$ and contracts them by at most $1-4.3\varepsilon_0$, and $(1-4.3\varepsilon_0)^{-1}\le1+7.6\varepsilon_0$ for $\varepsilon_0\le\tfrac1{10}$.

Put $Y_c=S(X\cap c)$. Given the counts, the $Y_c$ are independent sets of $n_c$ uniform points, and a tour of one set maps to a tour of the other, so $|L(X\cap c)-L(Y_c)|\le7.6\,\varepsilon_0L(Y_c)$. Now $\sum_cL(Y_c)$ is within $R(X)+\sqrt{V/\kappa}$ of $\beta\sqrt nA(X)$ with probability $1-\kappa$, by the mean and variance computation in the proof of Theorem~\ref{thm:id}, and Lemma~\ref{lem:part} applies to $X$. Therefore
\[
\bigl|L(X)-\beta\sqrt nA(X)\bigr|\le6\sqrt N+\bigl(R+\sqrt{V/\kappa}\bigr)+7.6\,\varepsilon_0\bigl(\beta\sqrt nA(X)+R+\sqrt{V/\kappa}\bigr). \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lipfine}]
As in the proof of Theorem~\ref{thm:fine}, with blocks the cells of the grid $N_1$ and $k=N/N_1$, write $D=\beta\sqrt n(A_{N_1}-A_N)=\frac{\beta}{\sqrt N}\sum_bG_b\ge0$. Proposition~\ref{prop:lip} on the grid $N_1$ gives $|L(X)-\beta\sqrt nA_{N_1}(X)|\le E_1$, which is the lower bound, and the variance bound $\Var(D)\le8\beta^2$ of Lemma~\ref{lem:sqrt} holds for any cell probabilities. For the mean, by Lemma~\ref{lem:sqrt},
\[
\E G_b\le\sqrt n\Bigl(\sqrt{k\,p_b}-\sum_{c\subset b}\sqrt{p_c}\Bigr)+\sum_{c\subset b}\frac{1}{2\sqrt{np_c}} .
\]
The second sum contributes $\frac{\beta}{\sqrt N}\sum_c\frac{1}{2\sqrt{np_c}}=\frac{\beta J_N}{2}\cdot\frac{N}{\sqrt n}$ to $\E D$. For the first, let $\bar p=p_b/k$. The inequality $\sqrt y\ge\sqrt{\bar p}+\frac{y-\bar p}{2\sqrt{\bar p}}-\frac{(y-\bar p)^2}{2\bar p^{3/2}}$, averaged over the cells of $b$, gives $\sqrt{k\,p_b}-\sum_{c\subset b}\sqrt{p_c}\le k\,\frac{\mathrm{var}_b(p_c)}{2\bar p^{3/2}}$. Two cells of the same block have probabilities differing by at most $\sqrt2\Lambda s_1/N$, so $\mathrm{var}_b(p_c)\le\Lambda^2s_1^2/(2N^2)$, and $\bar p\ge f_{\min}/N$. Hence the first term contributes at most
\[
\frac{\beta}{\sqrt N}\cdot N_1\cdot\sqrt n\,k\,\frac{\Lambda^2s_1^2}{4N^2}\cdot\frac{N^{3/2}}{f_{\min}^{3/2}}=\frac{\beta\Lambda^2}{4f_{\min}^{3/2}}\cdot\frac{\sqrt n}{N_1}
\]
to $\E D$.
\end{proof}

\section*{Provenance}

This paper was produced in working sessions with Claude (Anthropic). The author posed the question of how the classification of \cite{Shehab26} changes for quantum algorithms, pointed to earlier work on planted problems with quantum algorithms as a model, set as its aim to find where the quantum saving is more than quadratic, in view of the cost of quantum error correction, decided to restrict the paper to planted instances and to draw their phase diagram before and after, chose which lines to pursue and is responsible for the mathematical content. Claude derived the statements and proofs, assembled the chain of reductions of Section~\ref{sec:logdim} from the literature, wrote and ran every simulation reported here, produced the figures and drafted the text. The proofs are elementary; those of the results for the plane and for random points were checked in separate passes by instances of the same model that had not seen them written; those of Sections~\ref{sec:logdim} and~\ref{sec:natural} were derived again line by line in a later pass of the same sessions, not by a separate reader. None is machine-checked. Theorems quoted from the literature are marked as quoted where they are used, and The sources of Sections~\ref{sec:planted} and~\ref{sec:logdim} that we could obtain were each read in full by a separate instance of the model, which reported against the statements quoted from its source. Results quoted at second hand are attributed in the text to the paper that reports them.

\end{document}